\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tabularx,array,enumitem}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{leftmargin=1.8em,topsep=.4em,itemsep=.25em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\class}[1]{\mathsf{#1}}
\newcommand{\NISZK}{\class{NISZK}}
\newcommand{\TV}{\Delta}
\hypersetup{
  pdftitle={High Smooth Collision Entropy versus Concentration on a Small Set},
  pdfauthor={Saman Farhat},
  pdfsubject={The complexity of smooth entropy tests for circuit samplers},
  pdfkeywords={smooth collision entropy, circuit samplers, statistical zero knowledge, Renyi entropy, approximate counting}
}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{High smooth collision entropy}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={High Smooth Collision Entropy versus Concentration on a Small Set},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{High Smooth Collision Entropy versus Concentration on a Small Set}{Saman Farhat}

\begin{abstract}
We test the output law of a Boolean circuit with \(N\) fair input bits and \(m\le3N\) output bits. In the high case, redistributing at most \(\epsilon=N^{-2}\) of the mass can bring the probability that two independent draws agree down to \(2^{-(t+1)}\) or less. This means the smooth collision entropy is at least \(t+1\) bits. If the low case puts mass at least \(1-\eta\) on at most \(2^{t-1}\) outputs, the test is complete for non-interactive statistical zero knowledge (\(\NISZK\)) under deterministic polynomial-time many-one reductions, even with full support. On the domain where the cases are disjoint, this holds for fixed rational \(0<\eta<1/2\), for \(\eta=\epsilon\), and for \(\eta=1/2-c/\lceil\log_2 N\rceil\) with fixed rational \(c>(3/2)\ln 2\). If the low case has at most \(t-1\) bits of smooth collision entropy at the same radius, the test is \(\class{PP}\)-hard and belongs to \(\class{PP}^{\class{NP}}\). Hardness persists for every fixed finite R\'enyi order above one on both sides, even when the low radius increases to \(\epsilon(1+2^{-\lceil\sqrt N\rceil})\). At order two, doubling the low radius gives a \(\class{BPP}^{\class{NP}}\) algorithm and retains \(\NISZK\)-hardness with full support. At common radius \(\epsilon\) and common order \(\alpha\) with \(|\alpha-1|\le N^{-2}\), the test is \(\NISZK\)-complete for \(N\ge64\).
\end{abstract}


\section{Introduction}

A circuit can produce every \(m\)-bit string and still put nearly all its probability on a few of them. Take a set \(S\) of \(K=2^{t-1}\) strings by fixing the first \(m-t+1\) bits to zero, where \(1\le t<m\). With probability \(7/8\) output a uniform point of \(S\), and with probability \(1/8\) output a uniform \(m\)-bit string. Three selector bits and \(m\) further fair bits suffice. The resulting law \(P\) gives every string positive probability, yet
\[
 P(S)=\frac78+\frac18\,\frac{K}{2^m}.
\]
Given only a circuit and \(t\), how hard is it to distinguish such concentration on an unknown set from a distribution that spreads its mass widely?

We measure spread by the probability that two independent runs agree. The negative binary logarithm of this collision probability is the \emph{collision entropy}. We allow a small redistribution of probability before measuring it. For a circuit with \(N\) fair input bits and \(m\le3N\) output bits, put \(\epsilon=N^{-2}\). Our high clause asks whether moving at most \(\epsilon\) of the mass can reduce the collision probability to \(1/(4K)\) or less. Equivalently, the largest collision entropy attainable within this budget, the \emph{smooth collision entropy}, is at least \(t+1\) bits.

In the \emph{concentration promise}, some set of at most \(K\) outputs has mass at least \(1-\eta\) on a low input. We call \(\eta\) the leakage. At zero leakage this bounds the entire support, the set of possible outputs. Mu, Nassar, Rothblum and Vasudevan pair this support bound with the same smooth high clause~\cite[Definitions 3.7--3.8]{mnrv}. They compress blocks of outputs with a random map, or hash, to reduce the problem deterministically to testing closeness to uniform~\cite[Lemma 3.9]{mnrv}. For hardness they use randomized reductions via Approximate Injectivity, which asks whether most seeds have unique outputs or share their outputs with many other seeds~\cite[Definition 3.4 and Theorem 3.10]{mnrv}. The hardness range includes \(N^{-2}\) for large \(N\). Keret, Rothblum and Vasudevan use the same support condition~\cite[Definition A.3]{krv}. Berman et al.\ also bound the full support on the low side, pairing it with a bound on the largest probability on the high side~\cite[Definition 3.3]{mcrh}.

Already at leakage \(1/8\), the opening example qualifies as low despite its full support. Theorem~\ref{thm:near-complete} proves completeness for non-interactive statistical zero knowledge (\(\NISZK\)) under deterministic polynomial-time many-one reductions. In this proof model a prover sends one message after seeing a shared random string, and an efficient simulator can reproduce the verifier's view on high inputs up to negligible statistical error. The theorem allows any fixed rational leakage strictly between zero and one half, inverse-square leakage, and the schedules approaching one half in Table~\ref{tab:results}. We restrict to parameters for which the clauses are disjoint. Theorem~\ref{thm:finite-overlap} tests this condition exactly. The hardness construction gives every output positive probability on both sides.

To see why the verification works, return to \(S\). The probability that all \(b\) independent draws lie in \(S\) is at least \((7/8)^b\), a guarantee that tends to zero. Any map to \(bt\) bits sends these blocks into at most \(K^b\) strings, at most a fraction \(2^{-b}\) of the possible hash values. The ratio of these bounds is \((7/4)^b\). We choose a random linear map and include its description in the output. Shannon entropy measures the mean of the negative log probability of the observed output. The large ratio forces a loss in this mean relative to uniformity, even when the event itself is rare. On a high input the collision bound keeps that loss small. Independent repetition turns the difference into a Shannon entropy test.

Now keep the high clause and change the low one. Fix a second budget \(\rho_N\ge\epsilon\). A low input must now have collision entropy at most \(t-1\) bits after \emph{every} redistribution of at most \(\rho_N\) of the mass. This \emph{two-radius promise} can detect a single heavy output. For example, mix a point mass of weight \(w\) with a uniform law of weight \(1-w\). At \(t=m-1\) the high clause asks whether the uniform law itself is within reach. Theorem~\ref{thm:hard} chooses \(w\) so that the uniform law is feasible when exactly half the seeds of another circuit are accepted. One more rejecting seed leaves enough mass on the point to force the low clause. Yet \(w\le2\epsilon\), so any \(K\) labels together have mass at most \(1/4+2\epsilon\). For large \(N\) this is too little for concentration even at leakage \(1/2\). The majority encoding gives hardness for \(\class{PP}\), the class defined by strict majority acceptance, at equal and even exponentially close radii.

Doubling the low radius lets the same construction reach uniformity in both cases. For arbitrary circuits, a gap between the radii gives us room to estimate how many seeds produce each sampled output. At the doubled pair we obtain a randomized polynomial-time algorithm with bounded error and access to a Boolean satisfiability oracle, denoted \(\class{BPP}^{\class{NP}}\) (Theorem~\ref{thm:separated}). At equal radii we use a majority computation with the same oracle, giving \(\class{PP}^{\class{NP}}\) (Theorem~\ref{thm:decision}).

How much influence can one heavy output have? R\'enyi entropy varies the power applied to the output probabilities, with collision entropy at order two and Shannon entropy at order one. At each fixed finite order above one, a single output still suffices for majority hardness. For orders sufficiently close to one, the smooth entropy stays within one bit of the original Shannon entropy. This gives deterministic \(\NISZK\)-completeness (Theorem~\ref{thm:near-one}).

Related work on circuit and program descriptions asks whether a circuit's output coordinates satisfy exact statistical identities~\cite{watsonexact}, whether a program reveals at most a given amount of information~\cite{yt}, or how accurately one can estimate the Shannon entropy of a low-degree polynomial map~\cite{dgrv}. Our comparisons use general circuits and a two-bit gap. To state them precisely we distinguish the probabilities a circuit can generate from those a redistribution can use.

\begin{table}[!htb]
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}P{.187\linewidth}P{.163\linewidth}P{.195\linewidth}Y@{}}
\toprule
Promise & Order & Radii & Complexity \\
\midrule
Concentration & \(2\) & \(\epsilon\) & \(\NISZK\)-complete with the leakage schedules below (Theorem~\ref{thm:near-complete}) \\
\midrule
Two-radius & Fixed finite \(\alpha>1\) & \((\epsilon,\epsilon)\) or \((\epsilon,\epsilon^+)\) & \(\class{PP}\)-hard (Theorem~\ref{thm:hard}) \\
Two-radius & \(2\) & \((\epsilon,\epsilon)\) or \((\epsilon,\epsilon^+)\) & \(\class{PP}\)-hard and in \(\class{PP}^{\class{NP}}\) (Theorem~\ref{thm:decision}) \\
Two-radius & \(2\) & \((\epsilon,2\epsilon)\) & \(\NISZK\)-hard with full support and in \(\class{BPP}^{\class{NP}}\) (Theorems~\ref{thm:robust},~\ref{thm:separated}) \\
Two-radius & \mbox{\(\lvert\alpha-1\rvert\le\epsilon\)} & \((\epsilon,\epsilon)\), \(N\ge64\) & \(\NISZK\)-complete (Theorem~\ref{thm:near-one}) \\
\midrule
Specified label & Fixed rational \(\alpha>1\) & \((\epsilon,\epsilon)\) or \((\epsilon,\epsilon^+)\) & \(\class{PP}\)-complete even with full support (Theorem~\ref{thm:family}, Proposition~\ref{prop:rational-family}) \\
Specified label & Fixed rational \(\alpha>1\) & Inverse-polynomial gap or larger & In \(\class{BPP}\) (Theorem~\ref{thm:family}, Proposition~\ref{prop:rational-family}) \\
Product & \(2\) & Range \(\mathcal R\) & \(\NISZK\)-complete (Corollary~\ref{cor:product-complete}) \\
\bottomrule
\end{tabularx}
\caption{Decision bounds under deterministic polynomial-time many-one reductions. The input is a circuit and \(t\), except in the product row, which gives the base circuit and \(k\). Write \(\epsilon=N^{-2}\) and \(\epsilon^+=\epsilon(1+2^{-\lceil\sqrt N\rceil})\). The equal, close and doubled collision pairs use \(N\ge2\). At order one, Proposition~\ref{prop:shannon} covers every \(N\ge1\). The concentration row uses fixed rational \(0<\eta<1/2\), \(\eta=\epsilon\), or \(\eta=1/2-c/\lceil\log_2 N\rceil\) with fixed rational \(c>(3/2)\ln2\), on the disjoint domain. In the specified-label rows the input also identifies one most probable output and all other probabilities are equal. Thresholds are \(t+1\) and \(t-1\), except in the product row. There \(r\) is the number of independent copies, the thresholds are \(rk\pm r/2\), and \(\mathcal R\) means \(\epsilon\le\rho_Y\le\rho_N\le1-\epsilon\) for the final seed length.}
\label{tab:results}
\end{table}

\section{Sampler model and promises}\label{sec:model}

Give a Boolean circuit \(C\) a uniformly chosen string of \(N\ge1\) bits, called its \emph{seed}. The circuit has \(N\) explicit input wires and \(1\le m\le3N\) explicit output wires. We call the resulting sampler an \(N\)-coin sampler. If \(U_j\) denotes the uniform law on \(j\)-bit strings, the output law is \(P=C(U_N)\). Its alphabet consists of \(D=2^m\) labels. For a label \(x\), the \emph{fiber} \(C^{-1}(x)\) is the set of seeds that produce \(x\), so \(p_x=P(x)=|C^{-1}(x)|/2^N\). The labels with nonempty fibers form the support of \(P\). Full support means that all \(D\) fibers are nonempty. We measure running time in the length of the entire input encoding, including the circuit.

We use \(\log\) for the binary logarithm and \(\ln\) for the natural logarithm. Two independent runs agree with probability \(\sum_x p_x^2\), the \emph{collision probability}. Its negative binary logarithm is the collision entropy \(H_2(P)\). More generally, the R\'enyi entropy of finite real order \(\alpha>0\), \(\alpha\ne1\), and its limit at one, the Shannon entropy, are
\[
  H_\alpha(P)=\frac{1}{1-\alpha}\log\sum_x p_x^\alpha,
  \qquad H_1(P)=-\sum_x p_x\log p_x,
\]
where \(0\log0=0\). Thus \(H_1(P)\) is the mean of the \emph{self-information} \(-\log p_X\) of a draw \(X\sim P\). We also use the support entropy \(H_0(P)=\log|\operatorname{supp} P|\) and the min-entropy \(-\log\max_x p_x\). A uniform law on \(j\) labels has \(\log j\) bits at every order.

\begin{definition}[Smoothing]\label{def:smooth}
The least mass one must move to turn \(P\) into a law \(Q\) on the same alphabet is their \emph{total variation distance}
\[
 \TV(P,Q)=\tfrac12\sum_x |p_x-Q(x)|=\max_A|P(A)-Q(A)|.
\]
For \(0\le\rho\le1\), let \(B_\rho(P)\) consist of all normalized laws \(Q\) at distance at most \(\rho\) from \(P\). For each positive order define the smooth entropy, and at order two the corresponding minimum collision probability, by
\[
  H_\alpha^\rho(P)=\max_{Q\in B_\rho(P)} H_\alpha(Q),
  \qquad F_\rho(P)=2^{-H_2^\rho(P)}=\min_{Q\in B_\rho(P)}\sum_x Q(x)^2 .
\]
\end{definition}

The law \(Q\) may assign real probabilities to all \(D\) labels, even to labels that \(C\) never produces. We require no circuit for \(Q\). The ball is compact and the objectives are continuous, so the extrema are attained. We maximize entropy also when \(0<\alpha<1\). In this range Renner and Wolf minimize it~\cite[Definition I.1]{rennerwolf}.

\begin{definition}[Decision promises]\label{def:promises}
The input gives \(C\) and an integer \(1\le t\le m\). Put \(K=2^{t-1}\). A promised input satisfies one of two clauses, called high and low. The task is to accept high inputs and reject low inputs.
\begin{enumerate}
\item In the \emph{concentration promise}, the high clause is \(H_2^\rho(P)\ge t+1\). The low clause requires a set \(A\) of at most \(K\) labels with \(P(A)\ge1-\eta\). The leakage \(\eta\in[0,1]\) bounds the probability outside \(A\). The input does not identify \(A\). We restrict the parameters to those for which no sampler satisfies both clauses.
\item In the \emph{two-radius promise} of order \(\alpha>0\), the high and low clauses are respectively
\[
  H_\alpha^{\rho_Y}(P)\ge t+1,\qquad
  H_\alpha^{\rho_N}(P)\le t-1,\qquad
  0\le\rho_Y\le\rho_N\le1 .
\]
They are disjoint, since increasing the radius can only increase the maximum. The subscripts \(Y\) and \(N\) refer to the yes and no answers.
\end{enumerate}
Radii and leakage are rational, with a binary numerator and a positive binary denominator. They are supplied explicitly or prescribed by polynomial-time computable functions. Each result specifies an order or a schedule of orders indexed by \(N\).
\end{definition}

At order two a high witness is a law in the indicated ball with collision probability at most \(1/(4K)\). The two-radius low clause requires collision probability at least \(1/K\) throughout its ball. The concentration low clause also has an entropy formulation,
\[
 \min_{R\in B_\eta(P)} H_0(R)\le t-1.
\]
Indeed, a law supported on \(A\) is at distance at least \(1-P(A)\) from \(P\). If \(A\) is nonempty, transferring all the mass outside \(A\) to any one of its labels attains that distance. Thus at zero leakage we recover a bound on the entire support.

\subsection{Reductions and decision classes}

Unless stated otherwise, a reduction is a deterministic polynomial-time many-one map. It sends high inputs to high inputs and low inputs to low inputs. We impose no condition on inputs outside the promise. A problem is hard for a class if every problem in the class reduces to it, and complete if it also belongs to the class.

In a non-interactive statistical zero-knowledge proof, the prover and verifier see a common uniform random string. The prover sends a single message. On a high input the honest prover convinces the verifier with high probability. On a low input every prover succeeds with small probability. On high inputs a polynomial-time simulator must reproduce the joint law of the string and the honest message up to negligible total variation error, that is, error smaller than every inverse polynomial for all sufficiently large input lengths. We write \(\NISZK\) for the class of promise problems admitting such proofs.

In \(\class{PP}\) a polynomial-time machine using fair coins accepts a yes input on a strict majority of its computation paths and a no input on at most half. In \(\class{BPP}\) it must give the correct answer with probability at least \(2/3\). An \(\class{NP}\) oracle answers whether a given Boolean formula has a satisfying assignment. We indicate access to this oracle by a superscript \(\class{NP}\). Membership of a promise problem in a language class means that some language in the class agrees with both promised answers. We call such a language an \emph{extension}.

We use two \(\NISZK\)-complete problems of Goldreich, Sahai and Vadhan~\cite[Definitions 1.1--1.2 and Theorem 1.3]{gsv}. In \emph{Entropy Approximation} (EA), a circuit of Shannon entropy \(H\) and a positive integer \(k\) are given. The high clause is \(H>k+1\) and the low clause is \(H<k-1\). In \emph{Statistical Difference from Uniform} (SDU), a circuit produces an \(L\)-bit output. Its distance from \(U_L\) is strictly below \(1/L\) on high inputs and strictly above \(1-1/L\) on low inputs. These strict thresholds depend on the output length of the circuit submitted to SDU. All our SDU circuits have \(L\ge2\).

\section{The concentration promise}\label{sec:leak}

Suppose that a set \(A\) of \(K\) labels accounts for most of the output mass. We want to detect the effect of \(A\) without finding its labels. The difficulty is that a sample can fall outside \(A\), and the probability that a whole block stays in \(A\) can be small. We shall compare this probability with the fraction of possible hash values that the block can occupy.

\begin{theorem}[Positive leakage]\label{thm:near-complete}
Set \(\epsilon=N^{-2}\) and \(\rho=\epsilon\). Use the domain of triples \(N,m,t\) with \(N\ge1\), \(1\le t\le m\le3N\), and \(0\le\eta\le1\), for which the two concentration clauses are disjoint. Equivalently, include precisely the triples for which the test of Theorem~\ref{thm:finite-overlap} returns no overlap. In particular, every triple with \(\epsilon+\eta\le1/2\) is in this domain. On this domain the concentration promise is \(\NISZK\)-complete, by deterministic polynomial-time many-one reductions, for each of the following leakage schedules.
\begin{enumerate}
\item \(\eta\) is any fixed rational in \(0<\eta<1/2\).
\item \(\eta=N^{-2}\).
\item \(\eta=1/2-c/\lceil\log N\rceil\) for \(N\ge2\), with fixed rational \(c>(3/2)\ln 2\).
\end{enumerate}
Each schedule includes all sufficiently large \(N\), and the hardness reductions have full support on both sides.
\end{theorem}

We first check why the boundary \(\epsilon+\eta=1/2\) belongs to the disjoint domain. If \(Q\) witnesses the high clause and \(|A|\le K\), Cauchy--Schwarz gives
\[
     Q(A)^2\le K\sum_{x\in A} Q(x)^2\le \tfrac14 .
\]
Equality at \(Q(A)=1/2\) would use the entire collision allowance on \(A\), yet the other half of the mass would contribute a positive sum of squares. Thus \(Q(A)<1/2\), so \(P(A)<1/2+\epsilon\). This excludes the low clause whenever \(1-\eta\ge1/2+\epsilon\).

Small lengths do matter. With \(N=1\), \(m=2\) and \(t=1\), a constant sampler satisfies the low clause for every valid leakage. Its ball of radius one contains the uniform law on four labels, which witnesses the high clause. Section~\ref{sec:boundary} decides exactly when overlap is possible.

\subsection{The entropy of a public hash}

We compress a block of outputs by a random linear map and publish the map along with its value. The \emph{Shannon entropy deficit} of this joint output is its length in bits minus its Shannon entropy. For the exact-support promise, Mu et al.\ compare the joint output directly with the uniform law~\cite[Lemma 3.9]{mnrv}. With positive leakage we need to detect an event that can have small probability under both laws. Its contribution to the deficit depends on the ratio of the two probabilities.

Take \(b\ge1\) independent draws \(X_1,\ldots,X_b\) from \(P\), concatenate their \(d=bm\) bits and hash them to \(\ell=bt\) bits. The hash \(H\) is a binary \(\ell\)-by-\(d\) Toeplitz matrix, meaning that it is constant along diagonals. Its entry in position \((i,j)\) is \(a_{i-j}\), where the \(\sigma=d+\ell-1\) diagonal bits are independent and fair. All matrix operations are modulo two. For a nonzero difference vector whose first one is in column \(j_0\), row \(i\) uses \(a_{i-j_0}\) with coefficient one. Every other contributing index is smaller. Reading rows in increasing order therefore exposes a fresh fair bit at each step. The image of the difference is uniform, so distinct strings collide with probability \(2^{-\ell}\).

Write \(W=(H,H(X_1,\ldots,X_b))\), identifying \(H\) with its seed. This circuit takes \(bN+\sigma\) bits and outputs \(L=\sigma+\ell\) bits. For the two analyses put
\[
 z=2^{-b},\qquad p=(1-\eta)^b,\qquad \delta=1-(1-\rho)^b .
\]
On a low input, choose \(S\) as in Definition~\ref{def:promises}. All \(b\) draws land in \(S\) with probability at least \(p\). For each fixed \(h\), the image \(h(S^b)\) has size at most \(K^b=2^{\ell-b}\). Thus the event \(F=\{(h,y):y\in h(S^b)\}\) has \(W(F)\ge p\) and \(U_L(F)\le z\), giving \(\TV(W,U_L)\ge p-z\).

On a high input, pair a draw from \(P\) with a draw from a witness \(Q\) so that they disagree with probability \(\TV(P,Q)\le\rho\). Such a coupling matches the common mass \(\min(p_x,Q(x))\) at each label. Couple the \(b\) pairs independently and use the same \(H\) for both blocks. The output \(W_Q\) obtained from the \(Q\)-block differs from \(W\) with probability at most \(\delta\).

To compute the collision probability of \(W_Q\), first ask that two independent hash seeds agree, an event of probability \(2^{-\sigma}\). Conditional on agreement, identical input blocks always collide and distinct blocks collide with probability \(2^{-\ell}\). Hence
\[
 2^L\sum_y W_Q(y)^2
 \le 1+2^\ell\Bigl(\sum_x Q(x)^2\Bigr)^b\le1+z .
\]
Cauchy--Schwarz applied to \(W_Q-U_L\) now gives \(\TV(W,U_L)\le\delta+\sqrt z/2\). The hash already meets the strict SDU thresholds~\cite[Definition 1.1]{gsv} if \(\delta+\sqrt z/2<1/L\) and \(1-p+z<1/L\). The latter condition asks for \(p\) close to one. The next lemma lets us work with \(p\) as small as a constant multiple of \(z\).

For an event of probability \(v\), write \(h_2(v)\) for the entropy of its indicator. Write \(d_2(p\Vert z)\) for the relative entropy between two such indicators, the expected log likelihood ratio under the first law.

\begin{lemma}\label{lem:hash-deficit}
For \(\delta\le1/2\), high inputs satisfy
\[
 L-H_1(W)\le\log_2(1+z)+h_2(\delta)+\delta\ell .
\]
For \(p>z\), low inputs satisfy
\[
 L-H_1(W)\ge d_2(p\Vert z)\ge p\bigl(\log_2(p/z)-\log_2 e\bigr),
\]
where \(h_2(v)=-v\log v-(1-v)\log(1-v)\) is binary entropy and
\(d_2(p\Vert z)=p\log(p/z)+(1-p)\log((1-p)/(1-z))\) is binary relative entropy in bits. Endpoint values are given by continuity.
\end{lemma}
\begin{proof}
The Shannon entropy of \(W_Q\) is at least its collision entropy by Jensen's inequality for \(-\log\), and hence at least \(L-\log_2(1+z)\). Given \(W\), we can describe \(W_Q\) by a flag recording whether the hash values differ, followed on a mismatch by the \(\ell\)-bit value for \(Q\). Both outputs already specify the same seed. Since \(\delta\le1/2\), the conditional entropy costs at most \(h_2(\delta)+\delta\ell\). The chain rule gives the claimed high bound.

For the low bound, expand \(L-H_1(W)=\sum_y W(y)\log(W(y)/U_L(y))\). Combining terms within \(F\) and within its complement can only decrease this sum by the log-sum inequality. The result is \(d_2(W(F)\Vert U_L(F))\). When the first argument exceeds the second, binary relative entropy increases in the first and decreases in the second, as differentiation shows. We have \(W(F)\ge p>z\ge U_L(F)\), so the result is at least \(d_2(p\Vert z)\). Dropping the nonnegative term \(-(1-p)\log(1-z)\) and using \((1-p)\ln(1-p)\ge-p\) gives the last inequality, also at \(p=1\) by continuity.
\end{proof}

The deficit gap may be smaller than one bit. Independent repetition multiplies it by the number of copies, so we choose the block length to keep \(1/z\) polynomial.

\begin{proposition}\label{prop:leak-criterion}
Suppose an integer \(b\) can be chosen from public parameters so that \(2^b\) is polynomially bounded in the encoding length and satisfies
\begin{equation}
   [2(1-\eta)]^b\ge 8,\qquad
   \delta\le\tfrac12,\qquad h_2(\delta)+\delta bt\le 2^{-b}.
   \label{eq:leak-criterion}
\end{equation}
A polynomial-time computable such choice gives a deterministic reduction to Shannon Entropy Approximation and to SDU.
\end{proposition}
\begin{proof}
The first condition says \(p/z\ge8\). Since \(\log e<2\), Lemma~\ref{lem:hash-deficit} gives a low deficit of at least \(8z\). On a high input the deficit is at most \(3z\), using \(\log(1+z)<2z\) and the other two conditions.

Set \(R=2^b\) and concatenate \(R\) independent copies of \(W\). Their total deficit is at most three bits on high inputs and at least eight on low inputs. Choose \(k=RL-5\). Since \(p\le1\), we have \(b\ge3\), so \(L=b(m+2t)-1\ge8\) and \(k\) is positive. The Shannon entropy of the \(RL\)-bit output is at least \(k+2>k+1\) or at most \(k-3<k-1\), respectively. The reduction constructs the circuit and threshold from the given parameters. Appendix~\ref{sec:sdu} uses these margins to construct an SDU instance.
\end{proof}

\subsection{Choosing the block length}
\begin{proof}[Proof of Theorem~\ref{thm:near-complete}]
For each schedule we first verify~\eqref{eq:leak-criterion} at large \(N\). We have \(\delta\le b/N^2\) and \(bt\le3bN\) throughout.

\emph{Fixed leakage.} Take the first integer \(b\ge1\) with \([2(1-\eta)]^b\ge8\). Rational comparisons suffice, and \(b\) is constant since \(2(1-\eta)>1\). Now \(h_2(\delta)+\delta bt\to0\), whereas \(2^{-b}\) stays fixed.

\emph{Inverse-square leakage.} For \(\eta=N^{-2}\), take \(b=4\) once \(N\ge1024\). Then \(\eta\le1/8\), \((7/4)^4>8\) and \(\delta\le4/N^2\le2^{-18}\). Using \(h_2(x)\le x(\log(1/x)+2)\) for \(0<x\le1/2\) gives
\[
     h_2(\delta)+\delta bt\le 20\cdot 2^{-18}+48/N<1/16 .
\]

\emph{Leakage approaching one half.} Put \(u=\lceil\log_2 N\rceil\), so \(\eta=1/2-c/u\). Here \(p/z=(1+2c/u)^b\). We need \(b\) large enough for this ratio to reach eight and small enough to keep \(2^{-b}\) above the coupling cost. Choose a rational \(\theta\) strictly between \((3\ln2)/(2c)\) and one, and take \(b=\lfloor\theta u\rfloor\). The ratio tends to \(e^{2c\theta}>8\), while
\[
 2^b\le(2N)^\theta,\qquad
 h_2(\delta)+\delta bt=O(u^2/N)=o(2^{-b}).
\]
For large \(N\) we have \(b\ge1\), \(0\le\eta\le1\) and \(\epsilon+\eta\le1/2\). The bit length of \(N-1\) gives \(u\), and the floor uses rational arithmetic. For example, at \(c=4\) one may take \(b=\lceil u/2\rceil\). For \(u\ge8\), the inequality \(\ln(1+x)\ge x\ln2\) on \([0,1]\) gives \((1+8/u)^b\ge16\), and \(2^b\le2\sqrt N\).

For each fixed schedule only finitely many seed lengths remain. On these lengths enumerate the seeds and sort the output counts. Accept exactly when the largest \(K\) counts have total probability less than \(1-\eta\). Disjointness makes this decision correct on the promise, and bounded \(N\) makes its cost polynomial in the circuit description. Map the two answers to fixed EA instances, a uniform three-bit output with \(k=1\) for high and a constant two-bit output with \(k=2\) for low. Theorem~\ref{thm:finite-overlap} also lets us test the parameter domain itself.

For hardness use the EA reduction in Section~\ref{sec:robust}. Its output has full support. On a high input it lies within \(3/(8N^2)\) of a law with collision entropy at least \(t+1\). On a low input the set \(T\) in Lemma~\ref{lem:finite-product} has size at most \(2^{t-1}\) and mass at least \(1-3/(8N^2)\). Each schedule allows this much leakage for all sufficiently large \(N\). To ensure that every output reaches that range, first replace exceptional EA instances as in the proof of Theorem~\ref{thm:robust}, then add a fixed number of ignored input wires to the base circuit before forming the product.
\end{proof}

The constant \((3/2)\ln2\) comes from the two demands on \(b\). At \(t=N-1\) and \(N\ge2\), condition~\eqref{eq:leak-criterion} forces \(2^{-b}\ge\delta b(N-1)\ge b/(2N)\), since \(\delta\ge N^{-2}\). For \(b\ge2\) this implies \(b\le\log N\le u\). If \(0<c\le(3/2)\ln2\), then \((1+2c/u)^b<e^{2c}\le8\). At \(b=1\) the ratio tends to one. Thus at this threshold every block length fails the criterion for large \(N\). Whether a different verifier works for these \(c\) remains open.

\subsection{One proof for several circuits}

To obtain a single proof, apply the SDU protocol to the circuit in Appendix~\ref{sec:sdu}, or to the first hash when it meets the strict SDU bounds. By Mu et al.~\cite[Lemma 3.3]{mnrv}, for a parameter \(v\) polynomial in the target wire lengths, the proof and common random string each have length \(\operatorname{poly}(v)\). The probabilities of rejecting an honest high proof and of accepting a low proof, and the simulator's statistical error, are all at most \(2^{-v}\). For error measured in the full encoding length \(n\), add \(n\) ignored input bits and choose \(v\) at least as large as both resulting wire lengths. The verifier and simulator run in polynomial time. The prover may be computationally unbounded.

Now take \(B\) individually promised instances of length \(n\). The tuple is high if every instance is high and low if at least one is low. Theorem~\ref{thm:near-complete} supplies the single-instance hypothesis of the strong batching theorem of Mu et al.~\cite[Theorem 1.1]{mnrv}. For \(B\le2^{n^{0.01}}\), their protocol uses one proof and a common random string, each of length \(\operatorname{poly}(n,\log B)\). Verification takes time \(\operatorname{poly}(n,B)\), with completeness, soundness and simulation errors negligible in \(n\) and \(B\). For example, at leakage \(1/8\) the proof length remains polynomial in \(n\) for \(B=2^{\lfloor n^{1/200}\rfloor}\).

\subsection{The finite overlap boundary}\label{sec:boundary}

Fix \(N,m,t,\rho,\eta\). Do the two concentration clauses hold simultaneously for some \(N\)-coin sampler? There are two different restrictions on the probabilities. A high witness may use real numbers, but each probability of the sampler must be a multiple of \(2^{-N}\). We first see what happens if we allow both laws to use real probabilities.

Enlarge the candidate set to exactly \(K=2^{t-1}\) labels in the alphabet of size \(D=2^m\). If a witness assigns it mass \(x\), Cauchy--Schwarz applied separately to the set and its complement bounds the collision probability below by
\[
      \frac{x^2}{K}+\frac{(1-x)^2}{D-K}.
\]
Equality requires uniform probabilities within each group. This is also the order-two specialization of Sason and Verd\'u's list bound~\cite[Theorem 8, (142)--(143)]{sasonverdu}, with a constant observation and a fixed list of size \(K\).

When \(D<4K\), even the uniform law has collision probability greater than \(1/(4K)\). Otherwise, setting the displayed expression equal to \(1/(4K)\) and taking the larger root gives the greatest mass that a high witness can put on the set,
\[
     x_*=\frac{K+\tfrac12\sqrt{(D-K)(D-4K)}}{D}.
\]
The two clauses therefore overlap for real-valued laws exactly when \(1-\eta\le\min(1,x_*+\rho)\). Total variation gives necessity. For sufficiency, start with the two-group witness of mass \(x_*\) and transfer \(\max(0,1-\eta-x_*)\) from its complement to the set. This produces the low law within distance \(\rho\) of the witness.

For circuits we can already locate the boundary near leakage \(1/2\) by rounding the mass of one label. We then give an exact test that accounts for all the integer counts.

\begin{proposition}\label{prop:disjoint-circuits}
Let \(\rho=N^{-2}\) and \(d=1/2-\eta\) with \(0\le d\le1/2\). If \(d\ge\rho\), the clauses are disjoint on every finite alphabet. If \(N\ge16\) and \(0\le d\le\rho-16\cdot2^{-N}\), an \(N\)-coin sampler with \(m=N\) and \(t=1\) satisfies both. At \(\eta=1/2\) there is such an overlapping sampler for every \(N\ge8\). The constructions have polynomial size and can be written in polynomial time from the wire lengths and a binary encoding of the rational margin.
\end{proposition}
\begin{proof}
A high input satisfies \(P(A)<1/2+\rho\) for every \(|A|\le K\) by the strict inequality following Theorem~\ref{thm:near-complete}. A low input needs \(P(A)\ge1/2+d\) for some such \(A\). These requirements are incompatible if \(d\ge\rho\).

Suppose \(N\ge16\) and \(0\le d\le\rho-16\cdot2^{-N}\). Order the seeds as integers starting at zero and let \(J=\lceil(1/2+d)2^N\rceil\). Output \(0^N\) on the first \(J\) seeds and the seed itself otherwise. The label \(0^N\) has probability \(p=J2^{-N}\ge1/2+d\), as required for \(t=1\). Rounding gives \(p\le1/2+d+2^{-N}\le3/4\), leaving \(M=2^N-J\ge2^{N-2}\) distinct other outputs.

Move \(\rho\) from \(0^N\) evenly to these \(M\) outputs. Its new mass is \(1/2-v\) for \(v=\rho-(p-1/2)\), where \(15\cdot2^{-N}\le v\le\rho\le1/2\). Since \(v(1-v)\ge v/2\), the new collision probability satisfies
\[
  (1/2-v)^2+\frac{(1/2+v)^2}{M}
    \le 1/4-v(1-v)+4\cdot2^{-N}<1/4 .
\]
The sampler needs only an integer comparison with \(J\).

At \(\eta=1/2\) we can dispense with rounding. If the first seed bit is zero, output \(0^N\). Otherwise output the seed. The first label has mass \(1/2\), and the other half is uniform on \(2^{N-1}\) labels. Transfer \(\rho\) from the first label evenly to the others. For \(N\ge8\), \(2^{N-1}\ge N^2\) and \(0<\rho\le1/4\), so the collision probability is at most
\[
 (1/2-\rho)^2+\rho(1/2+\rho)^2
 =1/4+\rho(-3/4+2\rho+\rho^2)\le1/4 .
\]
Here \(2\rho+\rho^2\le9/16<3/4\). The same circuit works at any larger leakage.
\end{proof}

For example, the clauses overlap at \(d=1/(2N^2)\) for large \(N\) and are disjoint at \(d=1/N^2\). For an exact decision at any given parameters we construct the most evenly distributed counts compatible with the low clause. If any low sampler admits a high witness, balancing the counts will give one for this particular sampler.

\begin{theorem}[Exact overlap test]\label{thm:finite-overlap}
Let \(N\ge1\) and \(1\le t\le m\le3N\) be integers, and let \(0\le\eta,\rho\le1\) be rational parameters for the concentration clauses. Put \(S=2^N\), \(D=2^m\), and \(K=2^{t-1}\), and define
\[
 s_{\mathrm{flat}}=K\lfloor S/D\rfloor+\min(K,S\bmod D),
 \qquad s_*=\max\{s_{\mathrm{flat}},\lceil S(1-\eta)\rceil\}.
\]
Distribute \(s_*\) seeds as evenly as possible over a designated set of \(K\) labels and \(S-s_*\) seeds as evenly as possible over the other \(D-K\) labels. Call the resulting law \(P_*\). There is an overlapping sampler if and only if
\[
        F_\rho(P_*)\le \frac{1}{4K}.
\]
The test and an affirmative witness circuit are computable in time polynomial in the wire lengths \(N,m\) and the bit lengths of the rationals.
\end{theorem}
\begin{proof}
An even allocation of \(h\) seeds to \(j\) bins gives \(\lfloor h/j\rfloor\) seeds to each bin and one extra to \(h\bmod j\) bins. We first show why the largest \(K\) counts of any sampler sum to at least \(s_{\mathrm{flat}}\).

Whenever two counts satisfy \(a\ge b+2\), move one seed from the larger to the smaller. The new pair is a convex combination of \((a,b)\) and \((b,a)\), with weight \(1/(a-b)\) on the swap. Thus every sum of \(K\) new counts is an average of sums of \(K\) old counts. The largest such sum cannot increase. Each move strictly decreases the integer sum of squares, so repeated moves end in an even allocation on all \(D\) labels. Its largest \(K\) counts sum to \(s_{\mathrm{flat}}\), also when \(S<D\) and some bins are empty.

Take a low sampler \(P\). Put the \(K\) largest counts first, breaking ties arbitrarily. Their sum \(s\) is at least \(s_{\mathrm{flat}}\) and at least \(\lceil S(1-\eta)\rceil\), hence at least \(s_*\). Fix the target counts of \(P_*\) in the two blocks. The smallest target in the first block is at least the largest in the second. Indeed this holds for the globally even allocation at \(s_{\mathrm{flat}}\), and increasing the first total can only raise its minimum and lower the other maximum.

While \(s>s_*\), some first-block count exceeds its target by at least one and some second-block count falls short by at least one. These counts differ by at least two, so the preceding move applies across blocks. Stop when the totals agree. No such move is needed if the totals agree initially, in particular if \(s_*=S\). Balance within each block and permute the bins to obtain \(P_*\).

Each move and permutation is represented by a doubly stochastic matrix, a nonnegative matrix whose rows and columns all sum to one. Their product \(M\) has the same property, and \(P_*=MP\). Apply the same matrix to a high witness \(Q\). The column sums and the triangle inequality give \(\TV(MP,MQ)\le\TV(P,Q)\). Jensen's inequality on each row, followed by summation over columns, gives \(\sum_x(MQ)(x)^2\le\sum_x Q(x)^2\). Thus \(MQ\) witnesses the high clause for \(P_*\). Conversely \(P_*\) already meets the low clause, so the test in the theorem suffices for overlap.

The algorithm need never perform the sequence of moves. Two integer divisions give at most four count values and their multiplicities. At radius zero evaluate their collision sum directly. If the uniform law is feasible, use \(1/D\). Otherwise \emph{clip} the counts by lowering those above an upper height and raising those below a lower height, moving \(S\rho\) seed units in each direction (Lemma~\ref{lem:clip}). Between successive count values each amount varies linearly with its height. The multiplicities give the slopes, so rational arithmetic finds the heights even when one equals a count. All numbers have polynomial bit length. The comparison with \(1/(4K)\) includes equality.

Finally, on a seed of integer rank \(i\) starting at zero, return \(i\bmod K\) if \(i<s_*\), and \(K+((i-s_*)\bmod(D-K))\) otherwise. This polynomial-size circuit realizes the two even allocations.
\end{proof}

Take \(N=m=3\), \(t=1\), \(\rho=1/8\) and \(\eta=1/2\). The candidate counts are \((4,1,1,1,1,0,0,0)\). Clipping gives \((3,1,1,1,1,1/3,1/3,1/3)\) by sharing one seed unit equally among the three empty bins. After division by eight the collision sum is \(5/24<1/4\). The sampler uses integer counts even though its optimal witness uses fractions.

\section{Full-support hardness from independent samples}\label{sec:robust}

The hardness reduction has to preserve two properties of a low input. A small set must capture almost all of the probability, and enough mass must stay on that set even after smoothing. The first property proves hardness for concentration. The second gives hardness when the low clause itself uses smooth collision entropy. A small uniform component gives every label positive probability in both cases.

\begin{theorem}\label{thm:robust}
For arbitrary circuit samplers, the two-bit collision-entropy problem at radii \(N^{-2},2N^{-2}\) is \(\NISZK\)-hard under deterministic polynomial-time many-one reductions. The reduction outputs a full-support distribution on both sides. The same circuit and integer threshold work for every pair
\[
 N^{-2}\ \le\ \rho_Y\ \le\ \rho_N\ \le\ 1-N^{-2}.
\]
For prescribed radii this applies to any polynomial-time computable rational pair in the range. If the radii are part of the input, the reduction can supply the doubled pair.
\end{theorem}

The construction uses \emph{product flattening}. In a long sequence of independent draws, the negative logarithm of the sequence probability is a sum of independent random variables. Most of the mass therefore lies on strings whose self-information is close to the sum of the individual entropies. Chen, G\"o\"os, Vadhan and Zhang~\cite[Lemma 1]{flatten} state this estimate in terms of one nearby law whose min-entropy and support entropy are both close to the product's Shannon entropy. We need explicit tail bounds in terms of the final seed length, since it determines both the mixing probability and the largest allowed redistribution.

Let the base circuit \(C\) use \(q\ge0\) seed bits and have \(\ell\ge1\) output bits. Write \(P=C(U_q)\) and \(H=H_1(P)\), and let \(k\) be the positive integer EA threshold. Choose
\[
 s=\max(16,q,\ell),\quad u=\lceil\log_2(2s)\rceil,\quad
 r=1024s^2u,\quad N=2rs,\quad \epsilon=N^{-2}.
\]
Divide the \(N\) input wires into \(rs\) data bits and \(rs\) selector bits. The data bits form \(r\) blocks of size \(s\). Each copy of \(C\) reads \(q\) bits of its own block, so the concatenated output has the product law \(P^{\otimes r}\) of \(r\) independent draws.

Set \(m=r\ell\) and \(b=\lceil\log(8N^2)\rceil\). If the first \(b\) selector bits are zero, return the first \(m\) data bits. Otherwise return the concatenated circuit outputs. The selector is independent of both alternatives. Since \(m\le N/2\), the uniform branch fits in the data wires. The selector also fits, since \(u\ge5\), \(\log s\le u-1\) and
\[
 \log N=11+3\log s+\log u\le4u+8\le7u,\qquad b\le3+14u\le rs .
\]
The circuit has polynomial size and exactly \(N\) inputs. Its output law is
\begin{equation}
 Y=(1-\theta)P^{\otimes r}+\theta U_m,\qquad
 \epsilon/16<\theta=2^{-b}\le\epsilon/8 .
 \label{eq:robust-product}
\end{equation}
The bounds on \(\theta\) follow from \(b-1<\log(8N^2)\le b\). To compute \(\lceil\log M\rceil\) for an integer \(M\ge2\), use the bit length of \(M-1\).

\begin{lemma}\label{lem:finite-product}
For the law in~\eqref{eq:robust-product} and every \(\epsilon\le\rho\le1-\epsilon\),
\[
 rH-r/4\ \le\ H_2^\rho(Y)\ \le\ rH+r/4 .
\]
\end{lemma}
\begin{proof}
Let \(X_1,\ldots,X_r\) be independent draws from \(P\), and let \(I=-\sum_i\log_2 P(X_i)\). Each summand has mean \(H\) and lies in \([0,s]\), since a possible output has at least one of the \(2^q\) seeds. Hoeffding's inequality~\cite[Theorem 2]{hoeffding} bounds each tail beyond \(rH\pm r/8\) by
\[
 \xi=\exp(-r/(32s^2))=\exp(-32u)\le\epsilon/4 .
\]
Indeed \(2\ln N+\ln4\le14u\ln2+\ln4<32u\). The two tails have different uses.

\emph{Finding a witness at the smallest radius.} Condition the product law on \(I\ge rH-r/8\). This discards at most \(\xi\) of the mass and leaves a normalized law with largest atom at most \(2^{-rH+r/8}/(1-\xi)\). Its collision probability is at most this largest atom. Conditioning changes the law by at most \(\xi\) in total variation, and mixing in the uniform branch costs at most \(\theta\). The conditional law is therefore within \(\xi+\theta\le3\epsilon/8\) of \(Y\). It has collision entropy at least \(rH-r/8+\log(1-\xi)\ge rH-r/4\), since \(\xi\le1/2\) and \(r/8\ge1\).

\emph{Bounding every witness at the largest radius.} Let \(T\) consist of the positive-probability product strings with \(I\le rH+r/8\). Each has probability at least \(2^{-rH-r/8}\), so \(|T|\le2^{rH+r/8}\). The product gives \(T\) mass at least \(1-\xi\), whence \(Y(T)\ge1-\xi-\theta\ge1-3\epsilon/8\). In particular, if \(H<k-1\) and \(t=rk\), then \(|T|<2^{t-7r/8}\le2^{t-1}\). This is the set needed in Theorem~\ref{thm:near-complete}.

Even at distance \(1-\epsilon\) from \(Y\), a law \(Q\) must retain \(Q(T)\ge\epsilon-\xi-\theta\ge\epsilon/2\). By Cauchy--Schwarz,
\[
 \sum_x Q(x)^2\ \ge\ \frac{Q(T)^2}{|T|}
 \ \ge\ (\epsilon/2)^2\,2^{-rH-r/8}.
\]
Taking negative logarithms gives \(H_2(Q)\le rH+r/8+2+4\log_2 N\le rH+r/4\), since \(2+28u\le r/8\). These two endpoint bounds hold throughout the interval by inclusion of the balls.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:robust}]
Start with EA~\cite[Definition 1.2 and Theorem 1.3]{gsv}. If the output is empty or \(k>\ell\), a promised instance must be low. Replace it by the circuit producing two constant bits with \(k=2\). We can now assume \(1\le k\le\ell\). Construct \(Y\) and set \(t=rk\), so \(1\le t\le m\).

On a high input \(H>k+1\), Lemma~\ref{lem:finite-product} gives \(H_2^{\rho_Y}(Y)>rk+3r/4>t+1\). On a low input \(H<k-1\), it gives \(H_2^{\rho_N}(Y)<rk-3r/4<t-1\). Both inequalities hold for every indicated pair of radii. The uniform branch gives full support, including after the preliminary replacement. The construction uses only the circuit, wire lengths and threshold. In particular, it need never locate \(T\).
\end{proof}

The reduction produces a gap proportional to \(r\). If the input supplies the base circuit, that larger gap allows a reduction in the reverse direction.

\begin{corollary}\label{cor:product-complete}
The following explicit-base product problem is \(\NISZK\)-complete under deterministic polynomial-time many-one reductions. The input supplies the base circuit and \(1\le k\le\ell\). The derived law is \(Y\) from~\eqref{eq:robust-product}, with the radius range of Theorem~\ref{thm:robust}. The high and low thresholds are \(rk+r/2\) and \(rk-r/2\), respectively. Thus the gap has a margin of \(r/2\) bits on each side of \(rk\).
\end{corollary}
\begin{proof}
The preceding reduction attains margins greater than \(3r/4\), so returning its normalized base circuit and threshold suffices for hardness. Conversely, when the margins are \(r/2\), Lemma~\ref{lem:finite-product} forces \(H\ge k+1/4\) on high inputs and \(H\le k-1/4\) on low inputs. Eight independent copies of the supplied base circuit have entropy at least \(8k+2\) or at most \(8k-2\). With threshold \(8k\) they meet the strict EA promise.
\end{proof}

\section{Counting hardness at equal and close radii}\label{sec:majority}

The product construction leaves a large margin on either side of the entropy threshold. For a counting reduction we want a change of just one seed to decide the answer. We can arrange this by putting extra mass on one output and choosing the smoothing radius to remove exactly the contribution corresponding to a tie.

In this section we write \(\varepsilon=N^{-2}\) for the high radius. Let \(\delta_{0^m}\) denote unit mass at \(0^m\). If a flag of probability \(w\) selects this label and the other branch returns an independent uniform string, the law is \(w\delta_{0^m}+(1-w)U_m\). Watson~\cite[proof of Claim 7]{watson} uses this construction to encode a multiplicative count gap in unsmoothed min-entropy. The same family attains the upper bound on a lower-order entropy when a higher-order entropy and the alphabet size are fixed~\cite[Theorem 3]{harremoes}. Here the flag probability depends on the rejection count, and it is the mass left after smoothing that distinguishes a strict excess from a tie.

\begin{theorem}\label{thm:hard}
Fix a finite real order \(\alpha>1\). At high radius \(\varepsilon=N^{-2}\), the two-radius promise is \(\class{PP}\)-hard under deterministic polynomial-time many-one reductions with low radius either \(\varepsilon\) or \(\varepsilon(1+2^{-\lceil\sqrt N\rceil})\), for \(N\ge2\). The output law has full support and is uniform away from a specified label. On the reduction images \(m=N/2\) and \(t=m-1\). For each integer \(L\ge2\), the same map works for all \(\alpha\) with \(\alpha/(\alpha-1)\le L\).
\end{theorem}
\begin{proof}
Use circuit majority with ties accepted as the source problem. To pass from strict majority to this convention, suppose the source has \(r_0\ge1\) bits and \(A\) accepting seeds. Add a selector bit. On one branch run the circuit and on the other accept the first \(2^{r_0-1}-1\) seeds in integer order. The new count is at least \(2^{r_0}\) exactly when \(A>2^{r_0-1}\). Conversely, accepting \(2^{r_0-1}+1\) seeds on the second branch turns a weak majority test into a strict one. Thus the tie-accepting problem is \(\class{PP}\)-complete.

Let the tie-accepting source have \(r\) input bits and rejection probability \(p\). Choose an integer \(L\ge\max\{2,\alpha/(\alpha-1)\}\). Take \(N\) to be the least power of two at least \([32L(r+1)]^2\), and put \(k=\log N\), \(m=N/2\), \(t=m-1\). This rounding uses integer bit lengths and increases the lower bound by a factor less than two. It makes the radius \(\varepsilon=N^{-2}=2^{-2k}\) an exact power of two.

Run the source on \(r\) input bits. Independently test whether \(2k-1\) fresh bits are all zero, an event of probability \(2\varepsilon\). If this event occurs and the source rejects, output \(0^m\). Otherwise return a uniform string from \(m\) further bits. The flag has probability \(w=2\varepsilon p<1\), so every label has positive probability. The same padding both supplies the needed wires and bounds the eventual entropy. Indeed \(k\le\sqrt N\), \(r\le\sqrt N/(32L)\) and \(L\le\sqrt N/32\) give
\[
             L(r+2k)\le\sqrt N/32+N/16\le m-2 .
\]
In particular \(r+(2k-1)+m<N\). Ignore the remaining bits to obtain exactly \(N\) input wires. The circuit has polynomial size for fixed \(L\).

If \(p\le1/2\), then \(\TV(P,U_m)=w(1-2^{-m})\le\varepsilon\). Thus \(U_m\) witnesses entropy \(m=t+1\), even in a tie.

If \(p>1/2\), integrality of the rejection count gives \(p\ge1/2+2^{-r}\). The distinguished label has mass \(w+(1-w)2^{-m}\), of which we need only the first term. For either low radius and every \(Q\in B_{\rho_N}(P)\),
\[
 Q(0^m)\ge w-\rho_N
   \ge 2^{1-r}\varepsilon-(\rho_N-\varepsilon)
   \ge 2^{-r}\varepsilon ,
\]
because \(\lceil\sqrt N\rceil\ge r\). The contribution of this one label bounds the power sum \(\sum_x Q(x)^\alpha\) from below. Since \(1/(1-\alpha)<0\), it bounds the entropy from above,
\[
 H_\alpha(Q)\le\frac{\alpha}{\alpha-1}\log\frac{1}{Q(0^m)}
                 \le L(r+2k)\le m-2=t-1 .
\]
Only the choice of \(L\) depends on the order.
\end{proof}

At collision order, it suffices to round \(64(r+1)^2\) up to a power of two. Then \(N\ge256\), \(r\le N/128\), \(k\le N/32\) and \(2(r+2k)\le9N/64\le m-2\). In either construction the low outputs have \(H_0(P)=m\), two bits above the exact-support cutoff \(t-1\) of Mu et al.~\cite[Definition 3.8]{mnrv}.

There is a consequence for public-coin proofs. In an Arthur--Merlin protocol (\(\class{AM}\)) the verifier sends random bits and the prover replies. Such a protocol for either hard promise would put \(\class{PP}\) in \(\class{AM}\). Then \(\class{AM}\) would contain \(\class{coNP}\), the class of complements of \(\class{NP}\) languages, since \(\class{coNP}\subseteq\class{PP}\). By Boppana, H{\aa}stad and Zachos~\cite{bhz}, the polynomial hierarchy would then collapse to its second level. That is, two alternating blocks of polynomially bounded quantifiers would suffice in place of any fixed number. An \(\NISZK\) proof would have the same consequence, since the verifier could send the shared string as the first message.

For orders approaching one from above, the factor \(\alpha/(\alpha-1)\) grows. The same argument still works whenever polynomial padding makes its product with \(r+2k\) small enough.

\begin{corollary}\label{cor:drift-hard}
Fix \(0<\beta<1\). The same two promises are \(\class{PP}\)-hard for an order schedule satisfying \(\alpha_N-1\ge N^{-\beta}\) for all sufficiently large \(N\).
\end{corollary}
\begin{proof}
Fix an integer \(d\ge2/(1-\beta)\) and take \(N=2^k\), with \(k=d\lceil\log_2(2(r+1))\rceil+k_0\). For fixed \(d,k_0\) this is polynomial in \(r\), and \(r\le N^{(1-\beta)/2}\). Choose the fixed \(k_0\) large enough that \(2k\le N^{(1-\beta)/2}\), the assumed schedule bound holds, and \(4N^{(1+\beta)/2}\le N/2-2\) on every output. Then
\[
 \frac{\alpha_N}{\alpha_N-1}(r+2k)
 \le (1+N^\beta)\,2N^{(1-\beta)/2}
 \le4N^{(1+\beta)/2}.
\]
The right side is at most \(m-2\) and bounds \(r+2k\) as well. Since \(\lceil\sqrt N\rceil\ge r\), the residual mass estimate in Theorem~\ref{thm:hard} still holds. The uniform witness in the other case is independent of the order. A certified choice of \(d\) and a threshold beyond which the schedule bound holds suffice to specify the reduction.
\end{proof}

\subsection{Circuits with a specified label and a uniform remainder}

At low radius \(2\varepsilon\) the ball around every output of the majority reduction contains \(U_m\), since \(w\le2\varepsilon\). To see what changes when the radii separate, consider all laws of this form. The input identifies the distinguished label, which we write as \(0^m\) after relabeling. For \(D=2^m\ge2\) and \(1/D\le a\le1\), put
\[
 P_a(0^m)=a,\qquad P_a(x)=\frac{1-a}{D-1}\quad(x\ne0^m).
\]
We are promised that the remaining probabilities are equal. The value of \(a\) must be inferred from the circuit. It includes the contribution of the uniform branch.

\begin{lemma}\label{lem:optimizer}
For any \(0\le\rho\le1\), set \(b=\max\{1/D,a-\rho\}\). Then
\[
 2^{-H_2^\rho(P_a)}=F(b),\qquad
 F(b)=b^2+\frac{(1-b)^2}{D-1}.
\]
\end{lemma}
\begin{proof}
Fix the mass \(z=Q(0^m)\) of a feasible law and average over permutations of the other labels. Convexity of total variation keeps the average feasible, and convexity of the sum of squares can only lower the objective. The average has distance \(|a-z|\) from \(P_a\) and collision sum \(F(z)\). This quadratic has its minimum at \(1/D\) and increases to the right. The feasible value closest to \(1/D\) is \(b\), attained by \(P_b\).
\end{proof}

For example, let the four probabilities be \(7/16,3/16,3/16,3/16\). At radius \(1/16\) the optimal probabilities are \(3/8,5/24,5/24,5/24\), with collision sum \(13/48\). At radius \(3/16\) the optimum is uniform. The input probabilities have power-of-two denominators, yet the optimal probabilities need not.

\begin{theorem}\label{thm:family}
On the family \(P_a\), the two-radius collision problem has an extension in \(\class{PP}\) for each binary-encoded rational radius pair, whether given or prescribed in polynomial time. At the two pairs of radii in Theorem~\ref{thm:hard} it is \(\class{PP}\)-complete, including under the full-support restriction. If \(\delta=\rho_N-\rho_Y\) has a known inverse-polynomial lower bound in the encoding length, it is in promise \(\class{BPP}\).
\end{theorem}
\begin{proof}
Use the midpoint \(\rho_*=(\rho_Y+\rho_N)/2\). Inclusion of the balls gives \(H_2^{\rho_*}(P_a)\ge t+1\) on high inputs and \(H_2^{\rho_*}(P_a)\le t-1\) on low inputs. By Lemma~\ref{lem:optimizer} we may accept exactly when
\[
 F(\max\{1/D,a-\rho_*\})\le2^{-t}.
\]

\emph{Exact comparison.} Let \(S=2^N\) and \(h=|\{z:C(z)=0^m\}|\), so \(a=h/S\). The left side is nondecreasing in the candidate count \(h\in[0,S]\). Binary search finds the last accepting integer, denoted here by \(K\), with \(O(N+1)\) rational comparisons. Each trial uses only the candidate count. The operands, including \(2^t,2^m,S\) and the squared denominators, have polynomial bit length.

Handle constant answers directly. For \(0\le K<S\), use one extra fair bit. On the first branch accept if \(C(z)\ne0^m\), and on the second accept the first \(K+1\) seeds. Exactly \(S-h+K+1\) of the \(2S\) paths accept. A strict majority is therefore equivalent to \(h\le K\), including equality. Theorem~\ref{thm:hard} supplies hardness for the two stated pairs.

\emph{Sampling when the radii separate.} Take \(s=\lceil16/\delta^2\rceil\) independent draws and project the fraction equal to \(0^m\) onto \([1/D,1]\), obtaining \(\hat a\). Projection cannot increase the error. Hoeffding's inequality~\cite[Theorem 2]{hoeffding} gives
\[
 \Pr[|\hat a-a|>\delta/4]\le2\exp(-s\delta^2/8)\le2e^{-2}<1/3.
\]
On the complementary event \(\TV(P_a,P_{\hat a})=|a-\hat a|\le\delta/4\). The triangle inequality yields
\[
 B_{\rho_Y}(P_a)\ \subseteq\ B_{\rho_*}(P_{\hat a})\
 \subseteq\ B_{\rho_N}(P_a).
\]
On a high input the middle ball contains a witness of entropy at least \(t+1\). On a low input every law in it has entropy at most \(t-1\). Thus we can use the same midpoint comparison with \(\hat a\). Both the sampling and the rational arithmetic take polynomial time for the stated lower bound on \(\delta\).
\end{proof}

For radii \(N^{-2}\) and \(2N^{-2}\), \(16N^4\) draws suffice. Estimating one probability works here because the specified label and the uniformity of the remainder determine the entire law.

\begin{proposition}\label{prop:rational-family}
For every fixed rational \(\alpha>1\), the two hard promises in Theorem~\ref{thm:hard} are \(\class{PP}\)-complete on the specified-label family, even with full support. This family is in promise \(\class{BPP}\) when the two radii have an inverse-polynomial separation.
\end{proposition}
\begin{proof}
For \(\alpha>1\), averaging in Lemma~\ref{lem:optimizer} works with the convex function \(x^\alpha\). With \(D=2^m\), \(a=P(0^m)\) and \(b=\max(1/D,a-\rho)\), the minimum power sum is
\[
 F_\alpha(b)=b^\alpha+(D-1)^{1-\alpha}(1-b)^\alpha .
\]
Differentiation shows that \(F_\alpha\) increases for \(b\ge1/D\), so the optimized entropy is nonincreasing there.

For rational \(b\) we can evaluate the entropy deterministically to within \(1/4\) bit in polynomial time. Indeed \(D^{1-\alpha}\le F_\alpha\le1\). Write the fixed rational order as \(\alpha=a_0/b_0\) in lowest terms. The powers require integer powers and nonnegative roots of fixed degree. Bisection to \(O_\alpha(m+1)\) fractional bits gives any required fixed relative accuracy in the sum. Scaling the sum by a power of two to bring it into \([1,2]\) then permits a constant-accuracy logarithm by bisection. The accuracy needed depends only on \(\alpha\).

Use the midpoint radius from Theorem~\ref{thm:family}. For a trial count \(h\) set \(b=\max(1/D,h/2^N-\rho_*)\) and pass the trial if the estimated entropy is at least \(t\). Rounding can affect the order of the answers inside the promise gap. Nevertheless every count at or below a promised high count passes, and every count at or above a promised low count fails.

Begin binary search with a passing endpoint at \(-1\) and a failing endpoint at \(2^N+1\). A failed trial lies above every promised high count, so we may replace the upper endpoint by that trial. A passed trial lies below every promised low count, so we may replace the lower endpoint. Once the endpoints are adjacent, the lower one separates the two promised groups. Implement this cutoff by the majority test of Theorem~\ref{thm:family}. For separated radii the same sample estimate gives the two ball inclusions in that proof, and an error of \(1/4\) bit still distinguishes the answers. Hardness follows from Theorem~\ref{thm:hard}.
\end{proof}

\section{Deciding smooth collision entropy on general circuits}\label{sec:decision}

For a general circuit there may be many heavy labels, and we are given none of them. To minimize collision probability we can take mass from the largest entries and distribute it among the smallest. Appendix~\ref{sec:exact} gives an exact algorithm with nested counting oracles. For the decision problem we can simplify the second step. Returning the removed mass uniformly costs at most \(1/D\) in collision probability, small enough to preserve a gap. We use two different ways of estimating the cost of the first step.

\begin{theorem}\label{thm:decision}
On arbitrary circuits, the two-bit collision-entropy promise at any binary-encoded rational common radius lies in \(\class{PP}^{\class{NP}}\). This is also an upper bound for any pair of rational radii in Definition~\ref{def:promises}. At \((N^{-2},N^{-2})\) and \((N^{-2},N^{-2}(1+2^{-\lceil\sqrt N\rceil}))\) it is \(\class{PP}\)-hard under deterministic polynomial-time many-one reductions, even with full support.
\end{theorem}

\subsection{The trimmed collision sum}

Allow ourselves to remove \(\rho\) of the probability and temporarily leave it unassigned. Among the remaining vectors we want the smallest sum of squares. We obtain it by capping every entry at a common height \(w_*\). To avoid finding this height exactly, we associate a lower bound \(B(u)\) with every trial height \(u\). A good trial must give a small \emph{relative} error, since the sum itself may be exponentially small.

\begin{lemma}\label{lem:trim}
Write \(p_x=P(x)\) and define the trimmed collision sum
\[
 G=\min\left\{\sum_x r_x^2:\ 0\le r_x\le p_x,\ \sum_x r_x=1-\rho\right\}.
\]
Then \(G\le F_\rho\le G+(2\rho-\rho^2)/D\). Write \(v_+=\max(v,0)\). When \(0<\rho<1\), let \(w_*\) be the unique solution in \((0,\max_x p_x)\) to \(\sum_x(p_x-w_*)_+=\rho\). Then \(r_x=\min(p_x,w_*)\) attains \(G\). Define
\[
 B(u)=\sum_x\big[p_x^2-(p_x-u)_+^2\big]-2\rho u,\qquad 0\le u\le1.
\]
For every \(u\in[0,1]\), \(B(u)\le G\), with equality at \(w_*\) in the interior case \(0<\rho<1\). In that case, for any \(\gamma\ge1\) and \(w_*\le u\le\min(1,\gamma w_*)\) we have \(G-B(u)\le(\gamma-1)^2G\).
\end{lemma}
\begin{proof}
Let \(Q\) be feasible for \(F_\rho\). The entries \(\min(p_x,Q(x))\) sum to \(1-\TV(P,Q)\ge1-\rho\). Reduce them further, if necessary, to leave mass \(1-\rho\). Their squared sum is at most that of \(Q\), giving \(G\le F_\rho\). Conversely, if \(r\) attains \(G\), put \(Q(x)=r_x+\rho/D\). Removing mass \(\rho\) and then adding it back gives \(\TV(P,Q)\le\rho\). Expansion yields
\[
 \sum_x Q(x)^2=G+\frac{2\rho(1-\rho)+\rho^2}{D}.
\]

For any retained vector in the definition of \(G\), the identity \(\sum_x2u(p_x-r_x)=2u\rho\) lets us write the objective as a sum of terms \(r_x^2+2u(p_x-r_x)\) minus \(2u\rho\). Minimize each term separately over \(0\le r_x\le p_x\). Its minimum is \(p_x^2-(p_x-u)_+^2\) at \(r_x=\min(p_x,u)\). Thus \(B(u)\le G\). The removed mass \(\sum_x(p_x-u)_+\) decreases continuously and strictly from one to zero as \(u\) runs from zero to \(\max_x p_x\). For \(0<\rho<1\) the unique \(w_*\) giving mass \(\rho\) makes the separate minimizers feasible together. Hence \(B(w_*)=G\).

To estimate the loss above \(w_*\), let \(k=|\{x:p_x>w_*\}|\). Differentiating gives \(B'(v)=2\sum_x(p_x-v)_+-2\rho\). For \(v\ge w_*\) only those \(k\) entries can affect the change in the sum, each by at most \(v-w_*\). Thus \(0\le-B'(v)\le2k(v-w_*)\). Integration gives \(G-B(u)\le k(u-w_*)^2\). The same \(k\) labels contribute \(kw_*^2\) to \(G\), proving the relative bound.
\end{proof}

\subsection{Testing a list of clipping heights}
\begin{proof}[Proof of Theorem~\ref{thm:decision}]
We first treat a common radius \(\rho\). Put \(\tau=2^{-t}\). If \(t=m\), a high input is impossible, so answer low. Otherwise \(1/D\le\tau/2\). At radius zero it suffices to count colliding pairs of seeds and accept if the count is at most \(\lfloor2^{2N-t}\rfloor\), using the extra-branch majority comparison of Theorem~\ref{thm:family}. At radius one the uniform law is feasible, so answer high. Take \(0<\rho=c/d<1\) in the given rational encoding from now on.

\emph{The gap and the trial heights.} The high clause gives \(G\le F_\rho\le\tau/2\). The low clause gives \(F_\rho\ge2\tau\), so \(G\ge2\tau-1/D\ge3\tau/2\) by Lemma~\ref{lem:trim}. We will detect a low input by finding a score above \(\tau\).

Fix \(\gamma=9/8\). List \(u=1,\gamma^{-1},\gamma^{-2},\ldots\) through the first term at most \(1/(dD)\). Since \(Dw_*\ge1-\rho\ge1/d\), some listed \(u\) satisfies \(w_*\le u\le\gamma w_*\). The list has \(O(m+\log d+1)\) terms, all rationals of polynomial bit length.

\emph{Deciding which terms to subtract.} Write \(S=2^N\) and \(h_x=|C^{-1}(x)|\). We need to recognize the labels with \(p_x\ge u\) in the expression for \(B(u)\). For each \(x\), use the randomized approximate counter of Appendix~\ref{sec:fiber-estimates} with a satisfiability oracle. Divide its estimate of \(h_x\) by \(S\) and restrict the result to \([0,1]\). A satisfiability query detects empty fibers exactly. Use enough independent repetitions to obtain
\[
 \Pr_z[p_x/\gamma\le\widehat p_x\le\gamma p_x]\ge1-\beta,
 \qquad \beta=1/(64D^2).
\]
Here \(z\) is a string of random bits of fixed polynomial length, padding shorter runs. Mark \(x\) if \(\widehat p_x\ge u/\gamma\), and let \(I_x(z)\) be the resulting indicator. Use the mark in the score
\[
 \widetilde B(u)=\sum_x\mathbb E_z
 \big[p_x^2-I_x(z)(p_x-u)^2\big]-2\rho u .
\]
The quadratic terms use the true counts. We will realize their expectation by branching over \(z\).

\emph{Controlling the error.} When the estimate is accurate, every label with \(p_x\ge u\) is marked. A marked label with \(p_x<u\) must have \(p_x\ge u/\gamma^2\). Marking it introduces an extra subtraction of at most \((u-p_x)^2\le(\gamma^2-1)^2p_x^2\). On failed estimates the absolute error of a term is at most one. Thus \(\widetilde B(u)\le B(u)+D\beta\) for every trial.

At a trial with \(w_*\le u\le\gamma w_*\), each \(p_x<u\) satisfies \(p_x\le\gamma\min(p_x,w_*)\). The sum of the extra subtractions on accurate estimates is therefore at most \(\gamma^2(\gamma^2-1)^2G\). Adding the loss from the choice of height in Lemma~\ref{lem:trim} gives
\[
 \widetilde B(u)\ge
 \left[1-(\gamma-1)^2-\gamma^2(\gamma^2-1)^2\right]G-D\beta
 \ \ge\ \tfrac78G-D\beta .
\]
Indeed \((\gamma-1)^2+\gamma^2(\gamma^2-1)^2<1/8\). Since \(D\beta=1/(64D)\le\tau/64\), every trial on a high input scores below \(\tau\), and at least one trial on a low input scores above \(\tau\).

\emph{Implementing a comparison.} For fixed \(u=a/b\), set \(L=b^2d\,2^t\) and \(R=2^{|z|}\). Substituting \(p_x=h_x/S\) and multiplying \(\widetilde B(u)-\tau\) by \(LRS^2\) gives the integer
\[
 \sum_{x,z}\Big[L(1-I_x(z))h_x^2+2LuS I_x(z)h_x
                    -Lu^2S^2 I_x(z)\Big]
          -LRS^2(2\rho u+\tau) .
\]
To count its terms, branch over the \(m\)-bit label \(x\) and the bits \(z\). Fixing these bits makes \(I_x(z)\) a deterministic computation with the same \(\class{NP}\) oracle. The factors \(1,h_x,h_x^2\) require zero, one or two independently guessed seeds mapping to \(x\). The integer coefficients have polynomial bit length. To multiply a count by a nonnegative coefficient, guess a binary integer of sufficient length and keep precisely the guesses below that coefficient.

Group positive and negative contributions, including the final constant, into two accepting-path counts. A difference of two such counts is a \(\class{GapP}^{\class{NP}}\) function. Its strict positivity is a \(\class{PP}^{\class{NP}}\) test, since we can pad the two machines to a common number of paths without increasing their accepting counts and complement the second machine on a separate branch.

The trial heights are fixed before we learn any comparison answer. Fortnow and Reingold~\cite{fortnowreingold} prove that \(\class{PP}\) is closed under polynomial-time truth-table reductions, which combine polynomially many such nonadaptive answers. Appendix~\ref{sec:closure} gives the sign calculation for the disjunction and its complement with the same satisfiability oracle throughout. We accept exactly when no score exceeds \(\tau\).

For separate radii take \(\rho=(\rho_Y+\rho_N)/2\). Monotonicity of smooth entropy carries both promised inequalities to this common radius. The hardness assertion follows from Theorem~\ref{thm:hard}.
\end{proof}

\subsection{A bounded-error algorithm when the radii differ}\label{sec:separated}

The previous proof estimates probabilities only to mark labels. With distinct radii, we can use estimates directly. Increasing \(\rho\) by \(\delta\) lowers the score at height \(u\) by \(2\delta u\). We shall estimate the score at the midpoint to within \(\delta u\) for every trial height, using the same sample each time. A multiplicative estimate of a fiber count \(h\) with factor \(a\ge1\) is a number between \(h/a\) and \(ah\). Amplification means repeating the estimation to reduce its failure probability.

\begin{theorem}\label{thm:separated}
For arbitrary circuit samplers, let \(\delta=\rho_N-\rho_Y>0\). The two-bit collision-entropy promise of Definition~\ref{def:promises} can be decided with error at most \(\zeta\), for \(0<\zeta<1/2\), by a randomized algorithm with an \(\class{NP}\) oracle. Its time is polynomial in the encoding length, \(1/\delta\) and \(\log(1/\zeta)\). It suffices to draw
\[
 k=\left\lceil 8\delta^{-2}\ln(4/\zeta)\right\rceil
\]
independent circuit outputs and obtain one amplified multiplicative fiber-count estimate per draw. In particular, for \(N\ge2\), the radii \(N^{-2},2N^{-2}\) give a \(\class{BPP}^{\class{NP}}\) decision procedure with at most \(20N^4\) outer circuit draws at error \(1/3\). The oracle costs are separate.
\end{theorem}
\begin{proof}
Write \(D=2^m\), \(\tau=2^{-t}\), and denote the quantities in Lemma~\ref{lem:trim} at radius \(\rho\) by \(G_\rho,B_\rho(u)\). If \(t=m\), answer low. For \(t\le m-1\) we have \(1/D\le\tau/2\), and if \(\rho_N=1\) the uniform law rules out the low clause. Hence we may assume \(t\le m-1\) and \(0<\rho_N<1\).

\emph{A bounded observation.} Draw \(X\sim P\) and let \(V=p_X\) be the probability of the observed label. Define \(f(z)=z\) for \(0\le z\le1\) and \(f(z)=2-1/z\) for \(z\ge1\). For every \(u>0\) we have
\begin{equation}
 B_\rho(u)=u\big(\mathbb E f(V/u)-2\rho\big).
 \label{eq:sampled-dual}
\end{equation}
Indeed \(p\,u f(p/u)=p^2-(p-u)_+^2\). Sampling \(X\) supplies the factor \(p\) in this identity. Unseen labels of probability zero contribute nothing, although the uniform restoration in Lemma~\ref{lem:trim} still uses all \(D\) labels. The function \(f\) is nondecreasing with values in \([0,2]\). Also \(z\mapsto f(e^z)\) has derivative of absolute value at most one, including at the join. The first property controls sampling error, the second the effect of estimating \(V\).

\emph{Sampling error.} For \(k\) independent circuit draws \(X_i\), put \(V_i=p_{X_i}>0\). Write \(F(v)=\Pr[V\le v]\) and let \(\widehat F_k(v)=k^{-1}|\{i:V_i\le v\}|\) be the empirical distribution function. The two-sided Dvoretzky--Kiefer--Wolfowitz inequality with Massart's constant~\cite{massart} gives
\[
 \Pr\!\left[\sup_v|\widehat F_k(v)-F(v)|>\delta/4\right]
   \le 2e^{-k\delta^2/8}\le\zeta/2 ,
\]
by the choice of \(k\). On the complementary event every upper half-line has empirical probability within \(\delta/4\) of its true probability. For any \(u>0\), express the mean of \(f(V/u)\) as the integral over \(s\in[0,2]\) of \(\Pr[f(V/u)>s]\), and do the same for the empirical mean. Each event is an upper half-line or a constant event. Integration bounds the difference of the means by \(\delta/2\) simultaneously for all \(u\), including distributions with ties.

\emph{Estimation error.} For each draw use Appendix~\ref{sec:fiber-estimates} to estimate \(|C^{-1}(X_i)|\) with factor \(1+\delta/4\) and failure probability at most \(\zeta/(2k)\). Divide by \(2^N\) to obtain \(\widehat p_i\). Conditional on the draws, a union bound gives failure probability at most \(\zeta/2\) for the entire set of estimates. When they succeed, the derivative bound gives
\[
 |f(\widehat p_i/u)-f(V_i/u)|\le\ln(1+\delta/4)\le\delta/4
\]
for every \(i\) and every \(u>0\).

\emph{Using the radius gap.} Put \(\rho_*=(\rho_N+\rho_Y)/2\) and compute
\[
 \widehat B(u)=u\left(k^{-1}\sum_{i=1}^k f(\widehat p_i/u)-2\rho_*\right).
\]
With probability at least \(1-\zeta\), \(|\widehat B(u)-B_{\rho_*}(u)|\le3\delta u/4\) for all \(u>0\). By~\eqref{eq:sampled-dual} each endpoint score differs from the exact midpoint score by \(\delta u\). We therefore have
\begin{equation}
 B_{\rho_N}(u)\ \le\ \widehat B(u)\ \le\ B_{\rho_Y}(u)
 \qquad\text{for every }u>0. \label{eq:radius-sandwich}
\end{equation}

\emph{Decision and cost.} Write \(\rho_N=c/d\) with \(0<c<d\). Test \(u=1,2/3,(2/3)^2,\ldots\) through the first value at most \(1/(dD)\). Return low if any \(\widehat B(u)>\tau\), and high otherwise. On a high input,~\eqref{eq:radius-sandwich} puts every score at most \(G_{\rho_Y}\le F_{\rho_Y}\le\tau/2\), including at \(\rho_Y=0\) where \(B_0(u)\le\sum_xp_x^2=G_0\).

On a low input, \(G_{\rho_N}\ge2\tau-1/D\ge3\tau/2\). The optimal height \(w\) at \(\rho_N\) satisfies \(Dw\ge1-\rho_N\ge1/d\), so some trial obeys \(w\le u\le3w/2\). For that trial Lemma~\ref{lem:trim} gives
\[
 \widehat B(u)\ge B_{\rho_N}(u)\ge\tfrac34 G_{\rho_N}
     \ge 9\tau/8>\tau .
\]
The strict separation of the scores covers equality at either entropy threshold.

All \(O(m+\log d+1)\) heights reuse the same draws and estimates. Evaluating \(f\) and comparing scores require only rational arithmetic with polynomial total bit length. A larger integer sample bound can be obtained by replacing the natural logarithm by the ceiling of the binary logarithm. For doubled radii at error \(1/3\), take \(20N^4\) directly since \(8\ln12<20\). Each of the \(k\) outer draws calls the amplified counter once. By Appendix~\ref{sec:fiber-estimates} the total number of satisfiability queries is
\[
 O\!\left(k(N+1)\log(2+\delta^{-1})\,\log\big((N+1)k/\zeta\big)\right)
\]
and each query has size polynomial in the circuit description and \(1/\delta\).
\end{proof}

\subsection{Relation to distributions with probability queries}

In the dual access model of Canonne and Rubinfeld~\cite[Definition 1]{canonnerubinfeld}, one oracle samples from a law and another gives the probability of any requested label. Herman~\cite[Section 1]{herman} uses a public-coin protocol in which a prover supplies approximate probabilities for uniformly chosen labels, with costs depending on the domain size. Here the circuit draws labels according to \(P\), and approximate counting supplies the probabilities of those same labels. This choice of sampling law is what gives the expectation in~\eqref{eq:sampled-dual}.

\section{Orders near Shannon entropy}\label{sec:orders}

One heavy output controls the majority reduction through the factor \(\alpha/(\alpha-1)\). Near order one this estimate becomes too large to be useful. We instead compare the smooth entropy directly with the Shannon entropy of the given circuit. Two errors enter this comparison. The first comes from moving probability, the second from changing the order. We bound them separately.

\begin{proposition}\label{prop:shannon}
At \(\rho_Y=\rho_N=N^{-2}\), the two-radius problem with Shannon entropy is \(\NISZK\)-complete under deterministic polynomial-time many-one reductions.
\end{proposition}
\begin{proof}
For \(0\le\rho\le1/2\), the classical continuity bound in Watrous~\cite[Theorem 5.14]{watrous} gives
\[
 0\le H_1^\rho(P)-H_1(P)\le h_2(\rho)+\rho\log(D-1)
 \le h_2(\rho)+\rho m .
\]
The lower bound holds because \(P\) belongs to its own ball. For the upper bound we may replace the actual distance by \(\rho\), since the right side is nondecreasing up to \(1/2\). At \(\rho=N^{-2}\), \(m\le3N\) and \(N\ge64\), the last expression is less than \(1/4\), using \(h_2(x)\le x(\log(1/x)+2)\).

For membership at these lengths, the original Shannon entropy is at least \(t+3/4\) on high inputs and at most \(t-1\) on low inputs. Four independent copies with threshold \(4t\) therefore meet the strict EA requirements \(H>4t+1\) and \(H<4t-1\), respectively~\cite[Definition 1.2 and Theorem 1.3]{gsv}.

For \(N<64\), both the seed space and the alphabet have bounded size. Enumerate the counts, clip them at the two heights of Appendix~\ref{sec:exact} when needed, and evaluate the Shannon entropy of the resulting maximizing law~\cite[Lemma 1 and Proposition 3]{hos} within \(1/4\) bit. The two-bit gap makes the answer unambiguous. This takes polynomial time in the circuit description. Map a high answer to a uniform three-bit output with \(k=1\) and a low answer to a constant two-bit output with \(k=2\).

For hardness let an EA instance use \(q\) seed bits, \(r\) output bits and threshold \(k\). If \(k>r\), only the low clause is possible, so first replace the instance by the fixed low EA instance above. With \(1\le k\le r\), take four independent copies, set \(t=4k\), and add ignored wires to reach \(N\ge\max\{64,4q,4r\}\). The output length is \(4r\le3N\). The radius is now determined by this padded \(N\). On high inputs the smooth Shannon entropy exceeds \(4k+4\). On low inputs the continuity bound keeps it below \(4k-4+1/4\).
\end{proof}

Changing the order also changes the objective being maximized. The useful fact here is that the same distribution attains the maximum for every positive order. Moreover, smoothing gives even its least likely label a positive lower bound on its probability.

\begin{theorem}\label{thm:near-one}
For \(N\ge64\), let \(\rho=N^{-2}\) and prescribe any order with
\[
             1-N^{-2}\le\alpha_N\le1+N^{-2}.
\]
The two-bit, common-radius promise on general circuits is \(\NISZK\)-complete under deterministic polynomial-time many-one reductions. The same maps work for the whole interval.
\end{theorem}
\begin{proof}
Let \(Q_*\) be the common maximizing law from Appendix~\ref{sec:exact}. It satisfies \(Q_*(x)\ge\rho/D\) for every \(x\). Hence the self-information \(I=-\log_2 Q_*(X)\), for \(X\sim Q_*\), lies in \([0,B]\) with \(B=m+\log_2(1/\rho)\). Write \(v=\alpha_N-1\). For \(v\ne0\) we claim
\[
 H_{1+v}(Q_*)=-v^{-1}\log_2\mathbb E[2^{-v I}],\qquad
 \big|H_{1+v}(Q_*)-H_1(Q_*)\big|\le \tfrac{\ln2}{8}|v|B^2 .
\]
The identity follows by expanding the expectation. For the estimate, center \(I\) at its mean \(H_1(Q_*)\). Jensen's inequality and Hoeffding's exponential-moment bound~\cite[Eq.~(4.16)]{hoeffding} give
\[
 1\le\mathbb E e^{-v\ln 2\,(I-\mathbb E I)}
     \le \exp\big((v\ln2)^2B^2/8\big).
\]
Take binary logarithms and divide by \(|v|\). This bounds the absolute difference for either sign of \(v\), and at \(v=0\) the difference vanishes.

Since both smooth entropies are attained at \(Q_*\), we may add the continuity error from Proposition~\ref{prop:shannon} to obtain
\[
 \big|H_{\alpha_N}^{\rho}(P)-H_1(P)\big|
 \le h_2(\rho)+m\rho+\tfrac{\ln2}{8}|\alpha_N-1|B^2 < 31/32 .
\]
For the numerical bound, \(2\log_2 N\le N/5\) when \(N\ge64\), so \(B\le16N/5\). The last term is at most \(32\ln(2)/25\). The first two sum to less than \(1/16\), using \(h_2(\rho)\le\rho\log_2(e/\rho)\) and \(m\rho\le3/N\).

Thus the original Shannon entropy is greater than \(t+1/32\) on high inputs and less than \(t-1/32\) on low inputs. Taking 64 independent copies and threshold \(64t\) gives a strict EA instance~\cite{gsv}. Conversely, given an EA circuit on \(q\) seed bits and \(\ell\) output bits with \(1\le k\le\ell\), take four copies, set \(t=4k\) and pad to \(N\ge\max(64,4q,4\ell)\). The original entropy quadruples, and the error of less than \(31/32\) bit leaves the required two-bit gap. If \(k>\ell\), use the fixed low EA instance first. Neither map has to evaluate \(\alpha_N\).
\end{proof}

Appendix~\ref{sec:order-examples} exhibits a circuit for which the comparison with the original Shannon entropy loses an unbounded number of bits at orders \(1\pm N^{-3/2}\).

\section{Open classifications}\label{sec:open}

On the specified-label family one count determines the law, and at the doubled radii even a sample estimate of that count suffices. For unrestricted circuits the algorithms in Section~\ref{sec:decision} use a satisfiability oracle. The lower bounds suggest two different questions.

\begin{enumerate}
\item At \((N^{-2},N^{-2})\), does the collision promise have an extension in ordinary \(\class{PP}\)? Theorem~\ref{thm:robust} would then give a \(\class{PP}\) extension for every \(\NISZK\) promise. Bouland et al.~\cite[Corollary 5.4 of the ECCC report]{bch} construct an oracle relative to which this containment fails even for \(\class{UPP}\), a generalization of \(\class{PP}\) allowing unbounded randomness. This rules out an argument for the containment that works unchanged relative to every oracle.
\item At \((N^{-2},2N^{-2})\), does the collision promise belong to \(\NISZK\)? Hardness already holds with full support. Corollary~\ref{cor:product-complete} gives membership for products when the base circuit is supplied and the gap grows with the number of copies. The question concerns the two-bit gap on an arbitrary circuit.
\end{enumerate}

For concentration, consider \(\eta=1/2-1/N\). The clauses are disjoint for \(N\ge2\), and the hardness reduction of Theorem~\ref{thm:near-complete} still applies for large \(N\). At \(t=N-1\), however,~\eqref{eq:leak-criterion} would require both \((1+2/N)^b\ge8\) and \(b=O(\log N)\). These are incompatible for large \(N\). Whether this promise admits a non-interactive statistical zero-knowledge proof remains open.

The intermediate orders \(1\pm N^{-3/2}\) leave a different gap. They lie outside Theorem~\ref{thm:near-one}, and the upper order approaches one too quickly for Corollary~\ref{cor:drift-hard}. The examples in Appendix~\ref{sec:order-examples} explain why the Shannon comparison fails to settle either equal-radius problem.

\appendix
\section{Clipping probabilities and computing the exact collision sum}\label{sec:exact}

Even if a circuit has exponentially many distinct output probabilities, two heights suffice to describe an optimal redistribution. Counts above the upper height are lowered to it, and counts below the lower height are raised to it. We first justify this rule in units of one seed. We then compute the two heights and the resulting collision sum without listing the fibers.

Put \(S=2^N\), \(D=2^m\) and \(h_x=|C^{-1}(x)|\), so \(P(x)=h_x/S\) and \(\sum_xh_x=S\). In these units the smoothing budget is \(R=S\rho\) and the uniform count is \(w=S/D\). For a real height \(z\), let \(E(z)\) be the amount removed by capping the counts at \(z\), and \(J(z)\) the amount needed to bring all counts up to at least \(z\). Thus
\[
 E(z)=\sum_x(h_x-z)_+,\qquad J(z)=\sum_x(z-h_x)_+,\qquad s_+=\max(s,0).
\]
At the mean height the amounts agree, \(E(w)=J(w)=S\TV(P,U_m)\). Recall that \(F_\rho(P)=2^{-H_2^\rho(P)}\) is the minimum collision probability.

\begin{lemma}\label{lem:clip}
At \(\rho=0\), \(F_\rho=\sum_xh_x^2/S^2\). If \(E(w)\le R\), then \(F_\rho=1/D\). In the remaining case there are unique \(0<\ell<w<u\le S\) satisfying \(J(\ell)=E(u)=R\). The minimizing probability of \(x\) is \(\min(u,\max(\ell,h_x))/S\).
\end{lemma}
\begin{proof}
At radius zero only \(P\) is feasible. If \(E(w)\le R\), we can reach the uniform law, which minimizes the collision probability by Cauchy--Schwarz. Otherwise, with \(\rho>0\), we have \(0<R<E(w)=J(w)\). Between \(w\) and the largest count, \(E\) decreases continuously and strictly to zero. Between the smallest count and \(w\), \(J\) increases continuously and strictly from zero. The stated heights therefore exist and are unique. Clipping moves exactly \(R\) units out of the top entries and into the bottom entries.

To prove optimality, fix an original count \(h\) and consider
\[
 y^2+2u(h-y)_+-2\ell(y-h)_+,\qquad y\ge0,
\]
whose two pieces have derivatives \(2(y-u)\) for \(y<h\) and \(2(y-\ell)\) for \(y>h\). The minimum occurs at \(y=\min(u,\max(\ell,h))\). For any feasible vector \(y_x=S Q(x)\), normalization makes the total increase equal to the total decrease, say \(r\le R\). Summing the coordinate inequalities gives
\[
 \sum_x y_x^2+2(u-\ell)r
 \ge \sum_x\min(u,\max(\ell,h_x))^2+2(u-\ell)R.
\]
Since \(u>\ell\), the clipped vector has the smallest squared norm.
\end{proof}

\subsection{A common optimizer for all positive orders}

A law \emph{majorizes} another if, after sorting each in decreasing order, every initial sum for the first is at least the corresponding sum for the second. Horodecki, Oppenheim and Sparaciari~\cite[Lemma 1]{hos} show that every law in the ball majorizes the clipped law \(Q_*\). Their \(\ell_1\) radius is twice our total variation radius. A function is Schur-concave if its value cannot decrease when one passes from a law to another that it majorizes. Their optimization result~\cite[Lemma 1 and Proposition 3]{hos} thus gives the same maximizer for every positive R\'enyi order.

For these entropies we can also argue directly. In the interior case replace \(y^2\) by the convex cost \(f(y)=y^\alpha\) for \(\alpha>1\), \(f(y)=-y^\alpha\) for \(0<\alpha<1\), or \(f(y)=y\log_2 y\) for \(\alpha=1\), setting \(f(0)=0\). Minimizing the sum of these costs maximizes the corresponding entropy after normalization. Replace \(2u\) and \(2\ell\) by \(f'(u)\) and \(f'(\ell)\). Since \(f'\) increases, the coordinate minimum is unchanged, and the total penalty is \((f'(u)-f'(\ell))r\). At radius zero there is only one law, and when uniform is feasible it maximizes every order.

For \(0<\rho\le1\) we also have \(Q_*(x)\ge\rho/D\) for all \(x\). This holds for the uniform law and otherwise follows from \(S\rho=J(\ell)\le D\ell\). On a binary alphabet the rule simply moves the success probability toward \(1/2\) until it reaches \(1/2\) or exhausts the budget.

\subsection{Exact computation from circuit preimages}

To use the rule on an implicit probability table, we ask for counts and moments above a trial height. Here \(\mathrm{FP}\) denotes deterministic polynomial-time function computation. A \(\#\mathrm P\) function counts the accepting branches of a nondeterministic polynomial-time machine. A superscript identifies the oracle available to that machine. Thus a function query can return an entire count, whereas a threshold query returns one bit.

\begin{theorem}\label{thm:exactcount}
For arbitrary circuit samplers and any binary-encoded rational radius \(\rho\in[0,1]\), the rational value \(F_\rho(P)\) is exactly computable in
\(\mathrm{FP}^{\#\mathrm P^{\mathrm{PP}}}\) with \(O(N+1)\) function-oracle queries. Each query counts paths of a nondeterministic polynomial-time machine using a PP test. Alternatively, threshold queries to \(\mathrm{PP}^{\mathrm{PP}}\) suffice to recover all those counts. All intermediate integers have \(O(N+m+b)\) bits, where \(b\) is the bit length of the encoded radius, apart from the given circuit and query descriptions.
\end{theorem}
\begin{proof}
For integer \(-1\le k\le S\), use the three sums
\[
 A_i(k)=\sum_{x:h_x>k}h_x^i \quad(i=0,1,2).
\]
The zeroth summand is one even for a zero count. To obtain \(A_i(k)\), guess an \(m\)-bit label \(x\) and \(i\) ordered \(N\)-bit seeds. Check that each seed maps to \(x\), and ask whether \(h_x>k\). A majority comparison padded to the binary threshold gives this \(\mathrm{PP}\) predicate. Each qualifying label contributes \(h_x^i\) paths, so one function query suffices for each sum.

The raw sum of squares is \(A_2(-1)\). For rational \(z\in[0,S]\), take \(k=\lfloor z\rfloor\). Splitting the counts above and below this cutoff gives
\[
 E(z)=A_1(k)-z A_0(k),\qquad
 J(z)=z(D-A_0(k))-(S-A_1(k)).
\]
In the second formula the complement has \(D-A_0(k)\) labels, including those with empty fibers. These formulas decide exactly whether \(E(w)\le R\).

In the interior case of Lemma~\ref{lem:clip}, find the least integer \(a+1\) with \(E(a+1)\le R\) and the greatest integer \(b_0\) with \(J(b_0)\le R\). Two binary searches on \([0,S]\) use at most \(2\lceil\log_2(S+1)\rceil\) comparisons in total, apart from constant endpoint tests. We have \(a<u\le a+1\) and \(b_0\le\ell<b_0+1\). Interpolating on these unit intervals gives
\[
 u=\frac{A_1(a)-R}{A_0(a)},\qquad
 \ell=\frac{R+S-A_1(b_0)}{D-A_0(b_0)}.
\]
Both denominators are positive because mass moves on both sides. Also \(b_0\le a\) since \(\ell<u\). The top group contributes its size times \(u^2\), the bottom group its size times \(\ell^2\), and the middle group retains its original counts. Hence
\begin{equation}
 S^2 F_\rho =
 A_0(a)u^2+\big(D-A_0(b_0)\big)\ell^2+A_2(b_0)-A_2(a).
 \label{eq:generalF}
\end{equation}
When \(u=a+1\), the top group includes ties at \(u\). When \(\ell=b_0\), the bottom group includes ties at \(\ell\). Neither assignment changes the sum. The bottom group includes all zero counts.

The sums \(A_0,A_1,A_2\) are bounded by \(D,S,S^2\), respectively. For \(\rho=c/d\) each height has denominator at most \(dD\) and numerator at most \(SdD\). Only a constant number of products of these integers occur in~\eqref{eq:generalF}. Each search comparison uses at most two function queries, and the final evaluation uses a constant number more. Alternatively, bisection recovers each function answer with \(O(m+2N+1)\) threshold queries in \(\mathrm{PP}^{\mathrm{PP}}\), using the padded majority comparison relative to \(\mathrm{PP}\). For a decision it suffices to compare the resulting rational directly with \(2^{-t}\).
\end{proof}

For example, the counts \((4,2,2,0)\) on eight seeds have mean two. At radius \(1/8\) we can move one seed unit. Clipping gives \((3,2,2,1)\) and \(F_{1/8}=18/64\). At radius \(1/4\) we reach the uniform law exactly.

\section{An explicit reduction to Statistical Difference from Uniform}\label{sec:sdu}

Goldreich, Sahai and Vadhan~\cite[Lemma 3.2 of the ECCC report]{gsv} transform a strict Shannon gap into near uniformity on high inputs and small support on low inputs. For the sampler of Proposition~\ref{prop:leak-criterion} we give the circuit explicitly. It suffices on the low side to find a small set carrying almost all of the mass. We track the final output length because it sets both strict SDU thresholds.

The sampler uses \(q_0=R(bN+\sigma)\) input bits and \(m_0=RL\) output bits. Its threshold is \(k=RL-5\), with \(1\le k<m_0\). We use the full margins proved in Proposition~\ref{prop:leak-criterion}. Its Shannon entropy is at least \(k+2\) on high inputs and at most \(k-3\) on low inputs.

Set \(s=\max(16,q_0,m_0)\) and \(a=64s^3\). Concatenate \(a\) independent copies and apply an independent Toeplitz hash to \(ak\) bits. Include the \(\sigma'=a(m_0+k)-1\) hash bits in the output. The new circuit uses \(aq_0+\sigma'\) input bits and has output length
\[
 L'=\sigma'+ak=a(m_0+2k)-1 .
\]

Each possible output of one copy has self-information at most \(q_0\le s\). For the sum over \(a\) copies, Hoeffding's inequality~\cite[Theorem 2]{hoeffding} bounds either tail at distance at least \(a\) from the mean by \(\beta=\exp(-2a/s^2)=\exp(-128s)\).

On a high input the mean is at least \(a(k+2)\). Except for mass at most \(\beta\), the product strings have self-information at least \(a(k+1)\). Conditioning on these strings leaves collision probability at most \(2^{-a(k+1)}/(1-\beta)\). The public hash calculation in Section~\ref{sec:leak}, together with the cost of conditioning, bounds the distance from \(U_{L'}\) by
\[
 \beta+\tfrac12\sqrt{2^{-a}/(1-\beta)} .
\]

On a low input the mean is at most \(a(k-3)\). With probability at least \(1-\beta\) the self-information is at most \(a(k-1)\). At most \(2^{a(k-1)}\) strings meet this bound. For each seed their image occupies at most a \(2^{-a}\) fraction of the \(ak\)-bit hash space. The event of lying in this image witnesses distance at least \(1-\beta-2^{-a}\) from \(U_{L'}\).

For \(s\ge16\), \(L'\le3as=192s^4<2^{8s}\), while \(\beta+2^{-a/2}<2^{-8s}\). Indeed each term is at most \(2^{-8s-1}\), strictly so for \(\beta\). As \(\beta\le1/2\), the high distance is strictly below \(1/L'\) and the low distance strictly above \(1-1/L'\), as required~\cite[Definition 1.1]{gsv}. Both circuit lengths are polynomial in the original encoding length.

\section{Counting details for the oracle algorithms}\label{sec:closure}

\subsection{Combining the majority comparisons}

For each trial height in Theorem~\ref{thm:decision} we have an integer gap \(g_i\), the difference of two accepting-path counts relative to a satisfiability oracle. We need one sign test for the event that at least one \(g_i\) is positive. The following argument gives the case of truth-table closure~\cite{fortnowreingold} needed here and keeps the oracle fixed.

Let \(k\ge1\) be the number of tests. Replace \(g_i\) by \(z_i=2g_i-1\) so that a zero gap becomes negative and \(z_i\) can never vanish. From the polynomial bounds on path lengths choose a polynomial \(b\) such that \(1\le|z_i|\le2^b\) for every \(i\). Put \(r=\lceil\log(4k)\rceil\) and define
\[
 A(z)=\prod_{j=0}^b(z+2^j)^2,\qquad
 T(z)=\frac{A(z)^r}{A(z)^r+A(-z)^r}.
\]
For \(1\le z\le2^b\), choose \(j=\lfloor\log z\rfloor\). Then \((z+2^j)^2\ge9(z-2^j)^2\), and every other factor in \(A(z)\) is at least its counterpart in \(A(-z)\). Hence \(A(z)>0\) and \(A(z)\ge9A(-z)\). For negative \(z\) in the corresponding range the roles reverse. The denominator is always positive, and \(T(z_i)\) differs from the indicator of \(g_i>0\) by at most \(9^{-r}\le1/(4k)\).

If all gaps are nonpositive, \(\sum_iT(z_i)\le1/4\). If any gap is positive, the sum is at least \(3/4\). Write \(D_i=A(z_i)^r+A(-z_i)^r\). Clearing the denominators in the comparison with \(1/2\) gives
\[
      2\sum_i A(z_i)^r\prod_{\ell\ne i}D_\ell-\prod_\ell D_\ell>0 .
\]
The integer on the left is a \(\class{GapP}^{\class{NP}}\) function. For sums and differences branch into the respective machines with the appropriate signs. For a product simulate the factors successively and retain the product of the path signs. The number of factors and the time on each path are polynomial, with the same oracle in every simulation. If the resulting integer is \(g\), the complementary test is \(1-g>0\).

\subsection{A query bound for approximate fiber counting}\label{sec:fiber-estimates}

We give the approximate counting procedure used in Section~\ref{sec:decision} and derive the query bound in Theorem~\ref{thm:separated}. For background on approximate counting see Stockmeyer~\cite{stockmeyer}. The idea is to thin a large fiber at several rates until one of the resulting counts is small enough to measure and large enough to have small relative error.

Fix a label \(x\) and put \(h=|C^{-1}(x)|\). Given \(0<\lambda\le1\) and \(0<\beta<1/2\), we seek an estimate in \([h/(1+\lambda),(1+\lambda)h]\) with probability at least \(1-\beta\). We will use
\[
 O\!\left((N+1)\log(2+\lambda^{-1})\log((N+1)/\beta)\right),
\]
satisfiability queries of size polynomial in the circuit description and \(1/\lambda\).

Set \(B=\lceil128/\lambda^2\rceil\). To ask whether a set given by a circuit contains at least \(j\le8B\) seeds, ask for \(j\) distinct \(N\)-bit strings satisfying the circuit. Binary search with these queries gives the smaller of the true count and \(8B\) in \(O(\log B)\) queries. Apply this first to the whole fiber. If \(h<8B\), return the exact count, including when \(h=0\).

For \(i=1,\ldots,N\), choose a random affine hash \(y\mapsto Ay+b\) from \(N\) bits to \(i\) bits, with independent uniform binary entries in the matrix and offset and arithmetic modulo two. Count the fiber elements hashing to zero, again stopping at \(8B\). Let \(Z_i\) denote the count before truncation. Two distinct seeds have independent uniform images, since their difference has uniform image under \(A\) and the independent offset makes either individual image uniform. Thus \(\mu_i=\mathbb E Z_i=h/2^i\) and \(\operatorname{Var}(Z_i)\le\mu_i\).

If \(\mu_i<B/4\), Markov's inequality gives \(\Pr[Z_i\ge B]<1/4\). For \(\mu_i\ge B/4\), Chebyshev's inequality gives
\[
 \Pr\big[|Z_i-\mu_i|>\lambda\mu_i/2\big]\le
                  \frac{4}{\lambda^2\mu_i}\le\frac18 .
\]
At each \(i\) take an odd number \(O(\log((N+1)/\beta))\) of independent hashes and use the median count. A median fails its bound only if at least half of the trials fail. Hoeffding's inequality~\cite[Theorem 2]{hoeffding} and a union bound therefore give the following simultaneous guarantee with probability at least \(1-\beta\). All small-mean medians are below \(B\), and all other untruncated medians have relative error at most \(\lambda/2\). Truncating before or after taking a median gives the same observed value.

Since \(h\ge8B\), the means halve from \(\mu_1\ge4B\) to \(\mu_N\le1\). Some mean belongs to \([2B,4B]\), so on the stated event its median belongs to \([B,6B]\). Choose any \(i\) with observed median in that interval and multiply the median by \(2^i\). If none qualifies, return zero. On the stated event a qualifying median is untruncated and comes from a mean of at least \(B/4\). Its relative error is at most \(\lambda/2\), which suffices since \(1-\lambda/2\ge1/(1+\lambda)\). Counting the initial binary search and the searches for every hash gives the advertised query bound.

\section{Examples beyond the near-Shannon bound}\label{sec:order-examples}

\paragraph{A small atom at a fixed order.}
Let \(m\) be divisible by eight, put \(\beta=2^{-m/8}\) and take \(P=(1-\beta)U_m+\beta\delta_{0^m}\). The distance from uniform is only \(\beta(1-2^{-m})\). Yet for every integer \(j\ge2\) the contribution of \(0^m\) alone gives
\[
 H_j(P)\le\frac{j}{j-1}\log(1/\beta)\le m/4,\qquad H_j(U_m)=m.
\]
By concavity, \(H_1(P)\ge(1-\beta)m\). Thus the original law has nearly maximal Shannon entropy and much smaller higher-order entropies. Sk\'orski~\cite[Corollary 4]{skorski} gives related examples separating Shannon entropy from smooth collision entropy. For the law here all positive orders reach \(m\) as soon as the smoothing radius reaches the distance from uniform. The reduction in Theorem~\ref{thm:hard} makes the atom's weight depend on the count so that the budget suffices exactly on the desired side of a majority.

\paragraph{An intermediate schedule.}
Take a uniformly random \((N-1)\)-bit string. With probability \(1/2\) report it intact, and otherwise report a separate erasure symbol. One selector bit and the string itself give an \(N\)-coin sampler. Its output self-information is equally likely to be \(1\) or \(N\). Centering these two values at their mean \((N+1)/2\) and substituting in the power sum gives, for \(\lambda>0\),
\[
 H_1(P)-H_{1+\lambda}(P)
   =\lambda^{-1}\log_2\cosh\!\left(\frac{\lambda(N-1)\ln2}{2}\right).
\]
For \(\lambda=N^{-3/2}\), the expansion \(\ln\cosh x=x^2/2+O(x^4)\) at zero makes this gap asymptotic to \((\ln2)\sqrt N/8\).

Smoothing at \(\rho=N^{-2}\) recovers only \(O(N^{-1/2})\) bits at order \(1+\lambda\). Indeed the original power sum is at least \(2^{-\lambda N}\ge1/2\). Since the derivative of \(x^{1+\lambda}\) is at most \(1+\lambda\) on \([0,1]\), removing mass \(\rho\) decreases the sum by at most \((1+\lambda)\rho\), and adding mass can only increase it. The sum thus stays bounded away from zero for large \(N\). Taking the logarithm and dividing by \(\lambda\) costs \(O(\rho/\lambda)\).

For \(0<\lambda<1\), the same two values give
\[
 H_{1-\lambda}(P)-H_1(P)
 =\lambda^{-1}\log_2\cosh\!\left(\frac{\lambda(N-1)\ln2}{2}\right).
\]
Our smoothing convention can only increase \(H_{1-\lambda}\). Hence for both intermediate orders the difference between smooth entropy and the original Shannon entropy is unbounded. The complexity of the two tests remains open.

\pagebreak[2]
\paragraph{A four-output check on normalization.}
Appending a fair bit can reverse a comparison between entropies normalized by their maximum values. Consider a bit equal to one with probability \(\epsilon=2^{-16}\), and append an independent fair bit. Let \(P\) be their joint law. Use \(N=256\) coins, ignoring the unused ones, so that \(\rho=N^{-2}=\epsilon\). The two heavy labels each give up \(\epsilon/2\) and the two light labels each gain \(\epsilon/2\). Thus the common optimizer of Appendix~\ref{sec:exact} keeps the fair bit independent and changes the bias of the other bit to \(2\epsilon\).

First consider the biased bit alone, with the same padding and radius. Its optimal probability of one is \(q=2\epsilon=2^{-15}\), and the maximum entropy of a bit is one. Its order-\(1/4\) entropy exceeds \(2/15\), while the square root of its order-\(1/2\) entropy is less than \(2/15\). Indeed
\[
 1-q+q^{1/4}>1.073>2^{1/10},\qquad
 1+\sqrt q<1.006<2^{2/225}.
\]
The first expression bounds the order-\(1/4\) power sum from below, and the second bounds the order-\(1/2\) power sum from above.

For the joint law the maximum is two bits. After normalization the proposed inequality
\[
        H_{1/4}^{\rho}(P)/2\ \ge\ \big(H_{1/2}^{\rho}(P)/2\big)^{1/2}
\]
fails. The biased bit contributes less than \((4/3)\log_2(9/8)<1/4\) bit at order \(1/4\), since \((2\epsilon)^{1/4}<1/8\). The fair bit contributes one bit at both orders. The left side is therefore less than \(5/8\), while the right side is at least \(1/\sqrt2\). This example has full support and uses the same smoothing convention as Theorem~\ref{thm:near-one}.

\section*{Data availability}
No datasets were generated or analysed in this theoretical study. The mathematical constructions and proofs are included in the article.

\clearpage
\bibliographystyle{plain}
\bibliography{references}
\end{document}